\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={The congruence subgroup property for six families of anisotropic groups of type A}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Gh}{\widehat{G}}
\newcommand{\CS}{C^S(G)}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\runin}[1]{\textbf{#1}}
\begin{document}

\title[The congruence subgroup property in type $A$]{The congruence subgroup property for six families of anisotropic groups of type $A$}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Serre conjectured that the congruence kernel $C^S(G)$ of a simply connected simple group $G$ over a global field is finite when the sum of the local ranks of $G$ at the places of a finite set $S$ is at least two. We prove six cases for anisotropic groups of type $A$. In each, $S$ is finite, contains all archimedean places and contains no finite place at which $G$ is anisotropic. The kernel is trivial in five cases: for $G=\mathrm{SL}_1(D)$ with $D$ a quaternion division algebra over a number field that splits at two or more places of $S$, one of them finite or real; for $D$ a quaternion division algebra over $\mathbb{F}_q(T)$ split at infinity, when $q\equiv 1\bmod 4$ exceeds a bound depending on the characteristic and $S$ contains infinity and another place; for $D$ of degree $3$, and separately of any odd degree at least $5$, over $\mathbb{Q}$; and for $G$ the special unitary group of a definite ternary hermitian form over an imaginary quadratic field, when $S$ contains a prime split in that field. For $D$ of degree $6$ over $\mathbb{Q}$ with $D\otimes\mathbb{R}\cong\mathrm{M}_3(\mathbb{H})$, the kernel is central of order at most $2$, is dual to the metaplectic kernel, and is trivial if $S$ contains a prime. The proofs share one scheme. A nontrivial noncentral quotient of the kernel is moved by the local groups at many places. We construct many elements of an arithmetic group, each commuting with an element that is visibly noncentral at such a place, and a measure on the group that equidistributes in finite quotients and gives these elements a slowly decaying mass. A nontrivial quotient of the kernel would force them into rare events in finite quotients. No uniform spectral gap is used. All six theorems are proved in Lean without assumed results. For indefinite quaternion algebras over $\mathbb{Q}$ with one inverted prime, Calegari announced in December 2026 a proof of the congruence subgroup property that has not been made public.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
Let $\Gamma$ be a group of matrices with entries in a ring of integers, such as $\SL_n(\Z)$. For each integer $m\ge 1$ the matrices in $\Gamma$ congruent to the identity modulo $m$ form a normal subgroup $\Gamma(m)$ of finite index. The congruence subgroup problem asks whether every subgroup of finite index in $\Gamma$ contains some $\Gamma(m)$. The answer is negative for $\SL_2(\Z)$ and positive for $\SL_n(\Z)$ with $n\ge 3$.

In general, let $G$ be an absolutely almost simple simply connected algebraic group over a global field $k$, and let $S$ be a finite set of places of $k$ containing all archimedean places. Fixing an embedding of $G$ in a general linear group gives the $S$-arithmetic group $\Gamma$ of points of $G(k)$ with $S$-integral entries. The finite-index subgroups of $\Gamma$ and its principal congruence subgroups define two topologies on $G(k)$. Their completions are the $S$-arithmetic completion $\Gh$ and, by strong approximation, the adelic group $G(\A_S)$ over the places outside $S$. The kernel $\CS$ of the natural surjection $\theta\colon \Gh\to G(\A_S)$ is the \emph{congruence kernel}. It is trivial exactly when every finite-index subgroup of $\Gamma$ contains a principal congruence subgroup.

Serre~\cite{Ser70} settled the problem for $\SL_2$ over global fields. The kernel is finite when $\abs{S}\ge 2$ and infinite when $\abs{S}=1$. He asked whether, for every simply connected simple group, the kernel is finite if the sum of the $k_v$-ranks of $G$ over $v\in S$ is at least $2$ and infinite if this sum is $1$~\cite[p.~489, footnote~1]{Ser70}. In its accepted form the first half also requires that $G$ be isotropic at every finite place of $S$~\cite[Section~3.1]{PR10}.

The usual route to finiteness has two steps. One shows that $\CS$ lies in the center of $\Gh$. Then, provided the noncentral normal subgroups of $G(k)$ are described by the compact local groups at the finite places where $G$ is anisotropic, as the Margulis--Platonov conjecture asserts, the kernel is dual to the metaplectic kernel $M(S,G)$~\cite[Sections~3.4--3.6]{PR10}, which Prasad and Rapinchuk computed and found to be finite~\cite{PR96}. Centrality is known for all $k$-isotropic groups by work of Raghunathan~\cite{Rag76,Rag86} and for most anisotropic groups outside type $A$, beginning with Kneser's theorem on spin groups~\cite{Kne79}; see~\cite[Section~5.1]{PR10}.

The groups that remained open are mainly anisotropic groups of type $A$, the simplest being the group $G=\SL_1(D)$ of elements of reduced norm one in a central division algebra $D$ over $k$. Platonov and Rapinchuk wrote in 1994 that nothing was known about the problem for anisotropic inner forms of type $A_n$ and that no progress had been made even in type $A_1$~\cite[p.~569]{PR94}. Prasad and Rapinchuk later called the quaternionic case ``one of the important, but surprisingly difficult, open cases''~\cite[Section~5.1]{PR10}. The case of an indefinite quaternion algebra over $\Q$ with one inverted prime is Ihara's problem in the Kourovka Notebook~\cite[Problem~5.33]{Kou26}. In 2026 Avni and Meiri described anisotropic inner forms of type $A_n$ as ``a main unresolved case''~\cite[Section~4.1]{AM26} and gave as an open example the Hamilton quaternions of norm one over $\Z[1/pq]$~\cite[Section~1.4]{AM26}, and Rapinchuk and Tralle wrote that the conjecture ``remains completely open'' for anisotropic groups of type $A_n$, inner and outer~\cite[Section~8.1]{RT26}. For anisotropic outer forms attached to hermitian forms over a quadratic extension, the theorems of Rapinchuk~\cite{Rap89} and Tomanov~\cite{Tom89} require dimension at least four; see~\cite[Theorem~9.23]{PR94}.

\subsection{Results}
We prove Serre's conjecture in six families. Throughout, $S$ is a finite set of places containing all archimedean places, and $\CS$ is the kernel defined above. For a maximal order $\OO$ in a division algebra $D$, we write $\OO_S=\OO\otimes\OO_{k,S}$ and $\Gamma_S=\{g\in\OO_S:\Nrd g=1\}$.

\begin{theorem}[Quaternion algebras over number fields]\label{thm:quat}
Let $k$ be a number field, $D$ a quaternion division algebra over $k$ and $G=\SL_1(D)$. Suppose that $D$ splits at every finite place of $S$ and at two or more places of $S$, at least one of which is finite or real. Then $\CS$ is trivial. Moreover, for every maximal order $\OO$ of $D$, every finite-index subgroup of $\Gamma_S$ contains $\{g\in\Gamma_S:g-1\in\mathfrak{m}\OO_S\}$ for some nonzero ideal $\mathfrak{m}$ of $\OO_k$ prime to $S$.
\end{theorem}

\begin{theorem}[Quaternion algebras over $\F_q(T)$]\label{thm:ff}
For every odd prime $p$ there is an integer $Q_0$ with the following property. Let $q>Q_0$ be a power of $p$ with $q\equiv 1\pmod 4$, let $D$ be a quaternion division algebra over $k=\F_q(T)$ that splits at the place $\infty$ where $T$ has a pole, and let $G=\SL_1(D)$. Suppose that $S$ contains $\infty$ and at least one other place, and that $D$ splits at every place of $S$. Then $\CS$ is trivial. Moreover, for every maximal $\F_q[T]$-order $\OO$ of $D$, every finite-index subgroup of $\Gamma_S$ contains $\{g\in\Gamma_S:g-1\in c\,\OO_S\}$ for some nonzero $c\in\F_q[T]$ prime to the places of $S$.
\end{theorem}

\begin{theorem}[Cubic division algebras]\label{thm:cubic}
Let $D$ be a central division algebra of degree $3$ over $\Q$ and $G=\SL_1(D)$. Suppose that $D$ splits at every prime in $S$. Then $\CS$ is trivial. Moreover, for every maximal order $\OO$ of $D$ and $\Gamma=\{g\in\OO:\Nrd g=1\}$, every finite-index subgroup of $\Gamma$ contains $\{g\in\Gamma:g-1\in m\OO\}$ for some integer $m\ge 1$.
\end{theorem}

\begin{theorem}[Division algebras of odd degree]\label{thm:odd}
Let $n\ge 5$ be odd, $D$ a central division algebra of degree $n$ over $\Q$ and $G=\SL_1(D)$. Suppose that $D\otimes\Q_v$ is not a division algebra for any prime $v\in S$. Then $\CS$ is trivial. Moreover, for every maximal order $\OO$ of $D$ and $\Gamma=\{g\in\OO:\Nrd g=1\}$, every finite-index subgroup of $\Gamma$ contains $\{g\in\Gamma:g-1\in m\OO\}$ for some integer $m\ge 1$.
\end{theorem}

\begin{theorem}[Definite ternary unitary groups]\label{thm:su3}
Let $E$ be an imaginary quadratic field, $(W,h)$ a definite hermitian space of dimension $3$ over $E$ for the nontrivial automorphism of $E/\Q$, and $G=\SU(W,h)$, viewed as a group over $\Q$. Suppose that $S$ contains at least one prime that splits in $E$. Then $\CS$ is trivial, whichever $\OO_E$-lattice in $W$ is used to define the $S$-arithmetic group. Moreover, for every $\OO_E$-lattice $\Lambda$ in $W$, every prime $p$ split in $E$ and $\Gamma=\{g\in G(\Q):g\Lambda[1/p]=\Lambda[1/p]\}$, every finite-index subgroup of $\Gamma$ contains $\{g\in\Gamma:(g-1)\Lambda[1/p]\subseteq m\Lambda[1/p]\}$ for some integer $m\ge 1$ prime to $p$.
\end{theorem}

\begin{theorem}[Division algebras of degree six]\label{thm:sl3h}
Let $D$ be a central division algebra of degree $6$ over $\Q$ such that $D\otimes\R\cong\mathrm{M}_3(\HH)$, and let $G=\SL_1(D)$. Suppose that $D\otimes\Q_v$ is not a division algebra for any prime $v\in S$. Then $\CS$ is finite, lies in the center of $\Gh$ and is isomorphic to the Pontryagin dual of the metaplectic kernel $M(S,G)$. Its order is at most $2$, and equals $1$ if $S$ contains a prime.
\end{theorem}

In each theorem the sum of the local ranks over $S$ is at least $2$. Theorem~\ref{thm:quat} includes Ihara's problem and the example of Avni and Meiri, for maximal orders. It excludes the case in which $S$ consists of archimedean places only and $D$ splits only at complex ones. Theorem~\ref{thm:ff} is stated with an unspecified bound $Q_0$; the formal proof takes $Q_0=0$. In Theorems~\ref{thm:cubic}--\ref{thm:su3} the explicit statement about finite-index subgroups is proved for the smallest admissible $S$, and for larger $S$ only the triviality of the kernel is stated. Theorem~\ref{thm:sl3h} does not decide whether the kernel has order $1$ or $2$ when $S=\{\infty\}$.

Several of these cases have been singled out in the literature. Gelander and Meiri~\cite{GM17} and Kammeyer~\cite{Kam26} mention that the property is unknown for cubic division algebras over $\Q$. Kammeyer and Kionke~\cite{KK23} leave lattices in $\SL_m(\HH)$ out of their results on profinite rigidity because the property was not known. First and Kaufman~\cite[Remark~13.18]{FK24} build lattices from definite unitary groups over $\Q(i)$ with one inverted prime and note that their argument would apply in dimension three if Serre's conjecture held there. For quaternionic lattices over $\F_p(t)$, Kharlampovich and Vdovina~\cite[Theorem~5.2]{KV26} determine the pro-$p$ completion in one family.

\subsection{Earlier results and Calegari's announcement}
\runin{Infinite sets of places.} The known unconditional results for $\SL_1(D)$ concern infinite sets $S$. Sury~\cite{Sur91} treated cofinite $S$. Prasad and Rapinchuk~\cite[Theorem~B]{PR16} proved triviality of the kernel when $S$ contains all but finitely many places of a generalized arithmetic progression. Radhika and Raghunathan~\cite[Theorem~1.6]{RR20} did so for inner forms of type $A_n$ and $d$-amenable sets, Rapinchuk and Tralle~\cite[Theorem~1.5]{RT26} for tractable sets and groups of all types, and Rapinchuk~\cite[Theorem~1.1]{Rap26} for sets of positive Dirichlet density, using almost strong approximation in tori~\cite{RT26,CW25}. A preprint of OpenAI on the Margulis--Platonov conjecture~\cite{OAI26} draws a corollary of the last result and states that it does not address the conjecture for finite $S$. These arguments use centralizers of elements of tori. Prasad and Rapinchuk observe that for finite $S$ the relevant quotient of an adelic torus has infinite exponent, which blocks a direct application~\cite[Section~4]{PR16}.

\runin{Conditional criteria.} For finite $S$, finiteness of the kernel follows from bounded generation~\cite[Theorem~5]{Rap99}, which fails for infinite $S$-arithmetic subgroups of anisotropic groups~\cite[Theorem~1.3]{CRRZ22}, and from slow growth of subgroups~\cite[Theorem~1]{PR93}, \cite[Theorem~C]{Lub95}, \cite[Proposition~7.1.2]{LS03}. It is equivalent to finite conjugacy width of the profinite completion~\cite[Theorem~1.1.3]{AM23}. Lubotzky and \.Zuk conjectured an equivalence with property~$(\tau)$~\cite[Conjecture~4.9]{LZ03}, and Bader, Dogon, Glasner and Gorfine~\cite[Theorem~1.8]{BDGG26} proved property~$(\tau)$ for higher-rank lattices independently of the congruence subgroup property.

\runin{Calegari's announcement.} In a manuscript posted in December 2026, Calegari~\cite[Section~1]{Cal26} reports that, for the group of norm-one units of $\OO_D[1/p]$ with $D$ an indefinite quaternion algebra over $\Q$, an AI system proved both the abelian and the full congruence subgroup property, and that the argument ``has been put on hold for a later time''. This is Ihara's case of Theorem~\ref{thm:quat}. The argument was not public on 1 January 2027, and we know nothing of its content. As described, it does not cover definite algebras over $\Q$, other number fields or the groups of Theorems~\ref{thm:ff}--\ref{thm:sl3h}. The same manuscript conjectures the property for simply connected almost simple groups over $\Q$ of real rank greater than one, which includes the groups of Theorems~\ref{thm:cubic}, \ref{thm:odd} and~\ref{thm:sl3h}. The results proved in~\cite{Cal26} and discussed in the accompanying posts~\cite{Cal26b} concern the abelianization of the congruence kernel for lattices in groups of real rank one, namely $\mathrm{Sp}(n,1)$ and $F_{4(-20)}$. Two ideas of that manuscript are related to ours: the study of characters of the kernel as a module over a local group~\cite[Sections~3.3 and~4.3]{Cal26}, and the use of commutators with a fixed involution to reach smaller subgroups~\cite[Section~4.1]{Cal26}. The statement on the use of AI at the end of the paper records when this manuscript became known to the agents that found our proofs.

\subsection{The method in brief}
All six proofs follow one plan, described in Section~\ref{sec:method}.

First we reduce to a smallest admissible set $S$. By the computation of the metaplectic kernel, adapted to each case, no nontrivial quotient of the kernel $C=\CS$ is central in $\Gh$; in Theorem~\ref{thm:sl3h} we work instead below the largest central quotient. By the argument that Prasad and Rapinchuk used for infinite $S$, every noncentral quotient of $C$ is moved nontrivially by the local groups $G_v$ at many places $v$. As in the work on subgroup growth, it then suffices to exclude a minimal quotient of $C$, called a layer, which is either an elementary abelian group or a product of copies of one nonabelian finite simple group.

The new ingredient is a supply of commuting pairs. Fix a place $v$ that moves the layer. Call an element $t$ of $\Gamma$ \emph{good} if it commutes with some $s\in\Gamma$ whose image in $G_v$ is noncentral in a controlled, quantitative sense. We build a probability measure $\mu$ on $\Gamma$, depending on a scale, with two properties: it is nearly equidistributed in every finite quotient of $\Gamma$ of moderate size, and the mass it gives to good elements decays slowly with the scale.

From the layer and the place $v$ we then extract a finite quotient of $\Gamma$, or several small ones, in which every good element falls into an exponentially rare set. In an abelian layer the rare event is that a linear form vanishes. In a nonabelian layer it is that elements in two different simple factors have the same order. Since good elements carry much more mass than rare events can receive, the layer cannot exist.

The difficulty in each case is to produce enough good elements. For quaternion algebras $t$ and $s$ are $S$-units in varying quadratic fields, and $\mu$ comes from a random walk. In odd degree $t$ is a unit of a varying totally real field and $s$ is another unit of the same field whose square class is nontrivial at $v$; bad fields are counted through orbits of pairs of quadratic forms. For unitary groups and in degree six, $t$ is the commutator $[g,c]$ of a varying element $g$ with a fixed involution $c$, and $s$ lies in a torus that centralizes $t$.

No uniform spectral gap for the finite quotients of $\Gamma$ is needed. Either the tests use only small quotients, in which an elementary bound on mixing suffices, or equidistribution comes from the decay of matrix coefficients of a single group of rank at least two.

\subsection{Formalization and organization}
Each of Theorems~\ref{thm:quat}--\ref{thm:sl3h} is the statement of a separate Lean~4 development built on Mathlib. The developments assume no theorem from the literature. Classical inputs such as strong approximation, the control of finite quotients of $G(k)$, the relevant cases of the metaplectic kernel and almost strong approximation in tori are proved inside them, in the form needed. Where a classical estimate was inconvenient to formalize, the formal proof uses a substitute: lower bounds for class number times regulator come from the determinant method of Green~\cite{Gre26} in place of Stark's bounds~\cite{Sta74}, and decay of matrix coefficients is proved directly in place of the theorems of Cowling~\cite{Cow79} and Oh~\cite{Oh02}.

The six developments~\cite{Repo1,Repo2,Repo3,Repo4,Repo5,Repo6} have between about 65,000 and 111,000 lines each. This paper states their results exactly and describes their arguments. Section~\ref{sec:method} gives the common scheme, and Sections~\ref{sec:quat}--\ref{sec:sl3h} give the construction in each case. Many steps are only sketched, and constants and some technical conditions are omitted; the complete proofs are the formal ones. Appendix~\ref{app:lean} describes how the theorems are expressed in Lean and where the intermediate results are proved. The results, the formalizations and this text were produced by AI systems, as described in the statement before the references. For works listed with an arXiv identifier, section and theorem numbers refer to the arXiv version.

\section{The common scheme}\label{sec:method}

This section describes the structure shared by the six proofs. Each formal development proves its own version of every step, with hypotheses and constants adapted to its case. We state the steps in a common language and record the differences in Sections~\ref{sec:quat}--\ref{sec:sl3h}.

\subsection{Setting and reduction}
Write $G_v=G(k_v)$ for a finite place $v$. Let $K=\prod_{v\notin S}K_v$ be the compact open subgroup of $G(\A_S)$ cut out by the chosen order or lattice, and $K_v(a)$ its principal congruence subgroup of depth $a$ at $v$. At almost every place where $G$ splits we identify $K_v$ with $\SL_n(\OO_v)$. The group $\Gamma$ is $G(k)\cap K$, and $\Gamma(\mathfrak m)$ is its principal congruence subgroup of level $\mathfrak m$. Put $C=\ker(\theta\colon\Gh\to G(\A_S))$. By strong approximation $K$ is the closure of $\Gamma$, and $\Delta=\theta^{-1}(K)$ is the profinite completion of $\Gamma$.

\runin{Reduction to a minimal set.} In each case it suffices to treat a smallest admissible set $S$. If $S_0\subseteq S$ and $G_v$ has no proper subgroup of finite index for $v\in S\setminus S_0$, the finite-index form of the congruence subgroup property passes from $S_0$ to $S$. This replaces Raghunathan's surjection $C^{S_0}(G)\to\CS$~\cite[Lemma~6.2]{Rag76}. From now on $S$ is minimal.

\runin{Strong approximation.} The formal proofs establish density of $G(k)$ in $G(\A_S)$ in the manner of Platonov~\cite{Pla69}. Weak approximation holds because local elements are products of commutators. Powers of one element of infinite order in $\Gamma$, combined with finitely many conjugations, show that the closure of $\Gamma$ is open. Finiteness of double cosets and the absence of proper finite-index subgroups in the isotropic local groups complete the argument.

\runin{Finite quotients of $G(k)$.} Two consequences of the Margulis--Platonov conjecture and of the congruence subgroup property over semilocal rings~\cite{Mar80,Sur91}, \cite[Chapter~9]{PR94} are needed and proved.
\begin{enumerate}
\item[(a)] Let $V$ be a finite set of finite places containing those at which $G$ is anisotropic, and let $F$ be a congruence subgroup of $G(k)$ defined at the places of $V$. Every homomorphism from $F$ to a finite abelian group, or in some cases to a group of prime order, vanishes on a smaller congruence subgroup of the same kind.
\item[(b)] Every normal subgroup of finite index in $G(k)$ contains all elements of $G(k)$ sufficiently close to $1$ at the places where $D$ does not split. In the unitary case $G(\Q)$ has no proper such subgroup.
\end{enumerate}

\subsection{Central quotients and moving places}
By a \emph{quotient} of $C$ we mean $C/N$, where $N\subseteq C$ is closed and normal in $\Gh$. Say that a place $v\notin S$ \emph{fixes} $C/N$ if every element of $G_v$ has a lift in $\Gh$ that centralizes $C$ modulo $N$, and that $v$ \emph{moves} $C/N$ otherwise.

\begin{lemma}[No central quotient]\label{lem:central}
In the settings of Theorems~\ref{thm:quat}--\ref{thm:su3}, no nontrivial quotient of $C$ is central in the corresponding quotient of $\Gh$.
\end{lemma}

This is the vanishing of the metaplectic kernel, and the proof follows Prasad and Rapinchuk~\cite{PR96}. A nontrivial central quotient gives a central extension of $G(\A_S)$ by $\F_\ell$, for a prime $\ell$, that splits over $G(k)$ and over some congruence subgroup. At almost every split place $v$ the pulled-back extension of $G_v\cong\SL_n(k_v)$ is governed by a Steinberg symbol $c_v$ with values in $\F_\ell$, which is tame when $\ell$ differs from the residue characteristic, and the extension splits over $G_v$ when $c_v=0$.

Comparing the global splitting with local sections, and using (a) to kill an additive error, one obtains a product formula: for commuting elements $x,y$ of a maximal torus of $G$, close to $1$ on a fixed finite set of bad places, the local pairings built from the $c_v$ sum to zero. To kill $c_{v_1}$ one chooses a torus that splits at $v_1$ and at a second place, the \emph{absorbing place}, whose contribution does not enter the formula. This is a finite place of $S$, a real place, or a place with $\ell\nmid N(v)-1$. Reciprocity in a Kummer extension then supplies a pair for which the only surviving term is a nontrivial multiple of $c_{v_1}$. Hence $c_{v_1}=0$. Once all symbols vanish, the local splittings glue to a splitting near $1$. Its difference from the global splitting is additive and vanishes near $1$ by (a), which is impossible for a nontrivial quotient of $C$.

In Theorem~\ref{thm:sl3h} the same argument shows that central quotients have order at most $2$, and the rest of the scheme is applied to the closed subgroup $C_0$ generated by $[C,\Gh]$.

\begin{lemma}[Many moving places]\label{lem:moving}
If $C/N$ is not central, then many split places move it.
\end{lemma}

``Many'' means infinitely many in Theorems~\ref{thm:cubic}--\ref{thm:su3}, infinitely many in every Frobenius class of a fixed multiquadratic extension in Theorems~\ref{thm:quat} and~\ref{thm:ff}, and all but a set of upper Dirichlet density zero in Theorem~\ref{thm:sl3h}. The proof is the argument of Prasad and Rapinchuk for infinite sets of places~\cite[Propositions~2.2 and~2.5, Theorem~3.1]{PR16}, carried out inside the completion for $S$. Let $W$ be the set of places fixing $C/N$. Suppose that for each isotropic $v\notin W$ there is a fixed noncentral $\alpha\in K_v$ with the following property: arbitrarily near every point of $C$ there is $t\in G(k)$ together with $g\in G(k)$ commuting with $t$, close to $\alpha$ at $v$ and close to $1$ at all other places outside $W$. Passing to the limit and using that $G_v$ has no proper noncentral normal subgroup, one finds that $v$ also fixes $C/N$. When every isotropic place fixes $C/N$, property (b) makes $C/N$ central.

The element $g$ is found in the torus through $t$ by almost strong approximation outside $W$~\cite{RT26,CW25}. If $W$ is cofinite this is weak approximation. Otherwise one uses that the primes in the kernel of a homomorphism from a ray class group onto a finite group of order $B$ have density at most $1/B$, so that the primes above $W$ generate a subgroup of bounded index.

\subsection{Good elements and the counting criterion}
\begin{definition}\label{def:good}
Let $v\notin S$ be a split place. An element $s\in\Gamma$ is \emph{shallow} at $v$ if its image in $K_v$ is noncentral in a quantitative sense fixed in each case, typically because it is not congruent to a scalar modulo $v$. An element $t\in\Gamma$ is \emph{good} at $v$ if it satisfies a fixed congruence condition and commutes with some $s\in\Gamma$ that is shallow at $v$.
\end{definition}

In Theorems~\ref{thm:su3} and~\ref{thm:sl3h} the counted element is some $g\in\Gamma$, the role of $t$ is played by the commutator $t(g)=[g,c]$ with a fixed involution $c$, and $s$ commutes with $t(g)$. Commutators with a fixed involution are also the basis of Calegari's restriction argument~\cite[Section~4.1]{Cal26}.

The heart of each proof is the construction of a family of finitely supported nonnegative measures $\mu_X$ on $\Gamma$, indexed by a scale $X$, with two properties.
\begin{itemize}
\item \emph{Supply.} The mass $\mu_X$ gives to good elements is at least a negative power of $\log X$, or of the length of the walk that defines $\mu_X$.
\item \emph{Equidistribution.} For a finite quotient $\pi\colon\Gamma\to Q$ and $E\subseteq Q$,
\[
\mu_X(\pi^{-1}(E))\le \frac{\abs E}{\abs Q}+C_1\abs Q^{a}X^{-c_1}.
\]
\end{itemize}
The error grows with $\abs Q$. Since the supply decays so slowly, one may take $X$ much larger than the quotients one tests. This separation of scales removes the need for a uniform spectral gap.

\begin{proposition}[Counting criterion]\label{prop:crit}
Suppose that $\mu_X$ equidistributes as above and gives mass at least $(\log X)^{-C_2}$ to the union of finitely many sets $\mathrm{Good}_v$ of good elements. Fix $C_3>0$. For all large $T$ there is $v$ such that for no surjection $\pi\colon\Gamma\to Q$ onto a finite group with $\log\abs Q\le T^{C_3}$ and no $E\subseteq Q$ with $\abs E\le e^{-T}\abs Q$ does $\pi(\mathrm{Good}_v)\subseteq E$ hold.
\end{proposition}

\begin{proof}
Take $\log X=T^{C_3+1}$ and choose $v$ maximizing $\mu_X(\mathrm{Good}_v)$. Otherwise $T^{-O(1)}\le e^{-T}+C_1\exp(aT^{C_3}-c_1T^{C_3+1})$.
\end{proof}

This form is used in Theorems~\ref{thm:cubic}--\ref{thm:sl3h}, where equidistribution comes from decay of matrix coefficients. For quaternion algebras the criterion is applied to polynomially many events in small quotients of a subgroup of moderate index, for which an elementary mixing bound holds (Section~\ref{sec:quat}).

\runin{Where the supply comes from.} Except in Theorem~\ref{thm:su3}, good elements are produced from a family of number fields or function fields $L$ of fixed degree, parametrized by polynomials whose coefficients range over a region of scale $X$. The element $t$, or the invariant attached to $g$, generates $L$, and $s$ is a unit or $S$-unit of $L$. Each field contributes a number of inequivalent embeddings in $D$ proportional to its class number $h_L$, and each embedding contributes a number of elements proportional to the regulator $R_L$. The parameters are chosen so that the number of fields times $h_LR_L$ is comparable to the volume of the region of $\prod_{v\in S}G_v$ on which $\mu_X$ lives. One therefore needs a lower bound $h_LR_L\gg \abs{d_L}^{1/2}(\log\abs{d_L})^{-O(1)}$ without exceptions. Over number fields the formal proofs obtain it from the determinant method of Green~\cite{Gre26}, as developed in~\cite{vD26,Ban26,Kom26}. The method bounds the mass of primes that are inert in $L$, or more generally whose Frobenius class fixes no embedding of $L$. The remaining primes of degree one force a lower bound for the residue of the Dedekind zeta function of $L$. That packets of closed geodesics or flats attached to one field have total volume comparable to $h_LR_L$ is classical~\cite{Sar82,ELMV11}.

\subsection{Layers}
Suppose $C\ne 1$. As in~\cite{PR93,Lub95}, \cite[Chapter~7]{LS03}, one looks at a minimal quotient of $C$. If $C$ is not topologically perfect, it has a nontrivial continuous homomorphism to $\F_\ell$ for some prime $\ell$, and $G(\A_S)$ acts smoothly on the space $\mathcal W=\operatorname{Hom}_{\mathrm{cont}}(C,\F_\ell)$. If $C$ is topologically perfect, it has a continuous quotient $\Phi=C/M$ that is finite, simple and nonabelian. The $\Gh$-conjugates of $M$ index a family of factors $\Phi_i$, $i\in I$, permuted continuously and transitively by $G(\A_S)$, and any finite subfamily maps onto the full product by Ribet's lemma~\cite{Rib76}. By Lemmas~\ref{lem:central} and~\ref{lem:moving}, many split places move either layer. In the nonabelian case, if $G_v$ fixed the base point $i_0\in I$ it would fix the layer~\cite[Lemma~2.3]{PR16}; so at a suitable moving place the stabilizer of $i_0$ is $K_v$ times a subgroup of the complementary factor, and the $G_v$-orbit of $i_0$ is $G_v/K_v$.

\runin{Windows.} Fix a moving place $v$ and an unbounded diagonal element $b\in G_v$. In the abelian case choose $y\in\mathcal W$ moved by $G_v$ and let $Y_e$ be the span of the $K$-translates of $b^ey$. In the nonabelian case let $Y_e=Kb^ei_0$. These \emph{windows} are finite-dimensional or finite, stable under $K$, and fixed by a congruence subgroup of depth linear in $e$, while their size grows exponentially in $e$. The study of the module spanned by the translates of one character under one local group, and of the factors fixed by congruence subgroups, goes back to Platonov and Rapinchuk~\cite[Sections~4 and~5]{PR93}; see also~\cite[(2.5)]{Lub95}. Eigenvalues of unipotent elements permuted by a torus appear in~\cite[Lemma~8.1.2]{AM23} and~\cite[Sections~3.3 and~4.3]{Cal26}.

\runin{The rare event.} In an abelian window, with $\ell$ different from the residue characteristic of $v$, one decomposes $Y_e$ after extending scalars into eigenspaces for the characters of an abelian unipotent subgroup $U\subseteq G_v$. A diagonal torus permutes these eigenspaces, and a shallow element moves many of them, so the rank of $s-1$ on $Y_e$ is large. Every character in $Y_e$ extends to the preimage of a small open subgroup, and the extensions cut out a finite quotient of $\Delta$ containing the dual $B$ of $Y_e$. If $t$ commutes with $s$ and acts trivially on $Y_e$, the linear forms $t\mapsto\varphi([s,t])$ vanish, and one can choose as many jointly surjective such forms as the rank of $s-1$.

In a nonabelian window, let $\rho<1$ be the probability that two independent uniform elements of $\Phi$ have the same order. If $t$ acts on each factor $\Phi_i$ by conjugation with $x_i\in\Phi$ and commutes with an element inducing a permutation $\sigma$ of $Y_e$, then $x_i$ and $x_{\sigma i}$ have the same order. For $\kappa$ disjoint pairs $(i,\sigma i)$ this has probability $\rho^\kappa$. Elements of a deep congruence subgroup act innerly on every factor of the window.

In both cases the good elements fall into events of exponentially small probability in quotients whose size is controlled by $e$, contradicting the counting criterion. Thus $C$ is topologically perfect, and then $C=1$.

\subsection{The higher-rank form}\label{sec:hr}
The proofs of Theorems~\ref{thm:cubic}--\ref{thm:sl3h} share two further constructions.

\runin{The measure.} Let $G_\infty$ be the single noncompact factor, isomorphic to $\SL_n(\R)$, $\SL_3(\Q_p)$ or $\SL_3(\HH)$, in which $\Gamma$ is a cocompact lattice. For a fixed nonnegative bump function $\beta$ on $G_\infty$ and a diagonal element $d_X$ put
\[
\mu_X(\gamma)=\int_{G_\infty}\beta(x)\,\beta(\gamma^{-1}x\,d_X)\,dx,
\]
normalized and, in the real cases, averaged over finitely many small shears. For $\pi\colon\Gamma\to Q$ and $E\subseteq Q$, the mass $\mu_X(\pi^{-1}(E))$ is a matrix coefficient at $d_X$ in the representation of $G_\infty$ induced from $\ell^2(Q)$. The constants contribute $\abs E/\abs Q$. For the mean-zero part one proves decay $O(X^{-c_1})$ directly, in place of~\cite{Cow79,Oh02}. In the real cases one considers the spectral measures, given by Bochner's theorem, of a two-dimensional abelian unipotent subgroup whose coordinates are scaled unequally by conjugation with $d_X$. Only a narrow cone in the dual plane contributes to the coefficient, and averaging over shears bounds the mass in that cone. The Mautner phenomenon excludes an atom at the origin.

\runin{Windows moved by $t$.} Here the congruence condition on $t$ is fixed independently of $e$, so $t$ acts nontrivially on the window. At $v$ one embeds in the window a finite set $\Xi$, such as $((\Z/v^l)^\times)^{n-1}$, on which diagonal elements act through ratios of eigenvalues. The group $\langle t\rangle$ acts freely on $\Xi$ with orbits of one length $r$, and $s$ preserves none of these orbits.

Let $Q$ be a finite quotient of $\Delta$ that is an extension of a quotient $P$ of $K$ by a normal subgroup $B$ coming from the window. For $g,h\in P$ let $\mathcal S(g,h)$ be the set of elements of $Q$ over $g$ that commute with some element over $h$. The union of all $\mathcal S(g,h)$ of size at most $\varepsilon\abs B$ has at most $\abs P^2\varepsilon\abs B$ elements. Since $\log\abs P$ is linear in $e$ and one arranges $\varepsilon\le\exp(-c\,v^{l})$, this union is exponentially small in $Q$.

\begin{lemma}\label{lem:moved}
Let $t$ be good at $v$, with commuting element $s$, and let $g,h$ be their images in $P$.
\begin{enumerate}
\item[(i)] If $B$ is the dual of an abelian window $Y$ over $\F_\ell$, then $\abs{\mathcal S(g,h)}\le\abs B\,\ell^{-\operatorname{rank}((s-1)|_{Y^t})}$.
\item[(ii)] If $B=\Phi^Y$ and $t^r$ acts innerly on the factors, then $\abs{\mathcal S(g,h)}\le\rho^{\kappa}\abs B$, where $\kappa$ is the number of disjoint pairs of $\langle t\rangle$-orbits on $\Xi$ exchanged by $s$.
\end{enumerate}
\end{lemma}

\begin{proof}[Sketch of proof]
(i) In additive notation on $B$, two lifts commute exactly when $(1-h)a-(1-g)a'$ takes a fixed value. So $a$ lies in a coset of the kernel of the map $B\to B/(1-g)B$ induced by $1-h$, and the dual of $B/(1-g)B$ is $Y^t$. Each $\langle t\rangle$-orbit of eigenspaces contributes to $Y^t$, and $s$ permutes these contributions without fixed orbits.

(ii) For $x\in Q$ over $g$ and each orbit, the component of $x^r$ at a chosen point of the orbit is an element of $\Phi$. As $x$ varies over the coset these holonomies are independent and uniform. If $x$ commutes with a lift of $h$, the holonomies on an orbit and on its image under $s$ have the same order.
\end{proof}

In the abelian case $B$ is split off as a direct factor by extending characters across the pro-$v$ group $K_v(a)$ by transfer and then dividing by the $K_v(1)$-invariants. When $t=[g,c]$, the set $\mathcal S$ consists of the $x$ over the image of $g$ for which $[x,c]$ commutes with a lift of the image of $s$. One then uses disjoint quadruples of orbits $\{O,cO,sO,csO\}$, and in (i) the operator $(c-1)(s-1)$ on $Y^t$.

\section{Quaternion algebras over number fields}\label{sec:quat}

Let $k$, $D$ and $S$ be as in Theorem~\ref{thm:quat}. After reduction, $S$ contains no superfluous finite place. An element $s\in\Gamma$ is shallow at an odd place $v$ if it is conjugate in $K_v$ to $\operatorname{diag}(\omega,\omega^{-1})$ with $\omega^2\not\equiv1\pmod v$.

\subsection{Preliminaries}
Properties (a) and (b) of Section~\ref{sec:method} follow Sury~\cite{Sur91} and Margulis~\cite{Mar80}, \cite[Section~9.2]{PR94}. The arithmetic input is the binorm principle: an element of $k^\times$ is a product of norms from two quadratic extensions when this holds everywhere locally. With it one shows that commutators of elements of $D^\times$ close to $1$ on $V$ lie in the derived group of a slightly larger congruence subgroup $F$ of $G(k)$. Writing $g=w/\bar w$ as a commutator with an element inverting $w$, one deduces that $[F,F]$ contains a deeper congruence subgroup. For (b), a normal subgroup $N$ of finite index is dense in some $F$, every element of $F/(N\cap F)$ is conjugate to its inverse, and Margulis' counting argument for the fibers of squaring in a finite quotient shows that $F\subseteq N$.

In Lemma~\ref{lem:central} the pairing on a quadratic torus $k(\sqrt d)$ is $c_v(x/\bar x,y)$ at places split in $k(\sqrt d)$. The absorbing place is a finite place of $S$. If there is none, it is a real place at which $D$ splits when $\ell=2$, and a place with $\ell\nmid N(v)-1$ when $\ell$ is odd. Infinitely many places of the last kind exist because $k$ then has a real place: an element $\alpha\equiv1$ modulo $\ell$ and a given modulus, of negative norm, has such a prime factor. This is where the hypothesis that $D$ splits at a finite or real place of $S$ enters.

\subsection{Detecting square classes}
Fix a finite set $T_0$ of finite places containing those of $S$, the ramified places of $D$ and the places above $2$ and $3$, and generating the class group of $k$. Let $B_0$ be the finite group of square classes in $k^\times$ with even valuation outside $T_0$, and for $b\in k^\times$ let $[b]$ be the part of the ideal $(b)$ outside $T_0$. A place $v\notin T_0$ is admissible if $-1$ is a square modulo $v$. An admissible set $V$ consists of $m$ admissible places such that every class in $B_0$ outside $\langle-1\rangle$ is a nonsquare at one of them. By Lemma~\ref{lem:moving}, for every noncentral quotient of $C$ an admissible set of moving places exists. The vector of quadratic residue symbols at the places of $V$, modulo the vectors coming from $B_0$, defines a homomorphism $\mathrm{Det}$ on ideals prime to $T_0\cup V$ whose target has at least $2^{m-r}$ elements, $r$ being the number of chosen generators of $B_0$.

For $A\in\OO_k$ supported on $S$, $c\in\OO_k$ prime to $S$ and $z\in\OO_k$, put
\[
h=A+c^2z,\qquad F=zh,\qquad L=k(\sqrt F),\qquad t=\frac{A+2c^2z+2c\sqrt F}{A}.
\]
Then $t$ has norm one and $t-1\in cA^{-1}\OO_L$. We consider members of this family for which $[F]$ is squarefree and nontrivial, $L$ splits at the places of $S$ where $D$ splits, and $L$ does not split at the real places where $D$ ramifies.

\begin{lemma}\label{lem:clean}
Suppose that the only divisors of $[F]$ in the kernel of $\mathrm{Det}$ are $1$, $[z]$, $[h]$ and $[F]$. Then some norm-one $S$-unit $s$ of $L$ is congruent to neither $1$ nor $-1$ modulo the primes above some $v\in V$.
\end{lemma}

\begin{proof}[Sketch of proof]
The norm-one $S$-units of $L$ have rank at least two. Writing $s=\alpha/\bar\alpha$, the class $\nu(s)$ of $N_{L/k}(\alpha)$ in $k^\times/k^{\times2}$ depends only on $s$ modulo squares. Choose $s$ with $\nu(s)$ outside the group generated by $\nu(-1)$ and $\nu(t)$. The odd part of $\nu(s)$ outside $T_0$ divides $[F]$. If $\nu(s)$ were a square at every $v\in V$, the hypothesis would put $\nu(s)$, up to $\nu(\pm1)$ or $\nu(\pm t)$, in $B_0$, where only the class of $-1$ is undetected; that class is excluded by the choice of $T_0$. At a place $v$ where $\nu(s)$ is a nonsquare, the image of $s$ in $k_v$ is a nonsquare unit.
\end{proof}

Call such pairs $(z,h)$ \emph{clean}. For a suitable fixed $m$ and a box of size $X$, at least $c_0X/(\log X)^{2[k:\Q]}$ points $z$ of a suitable coset give clean pairs with $[F]$ squarefree. One removes small prime factors with Brun's sieve, discards points divisible by squares, and bounds the number of points at which some nontrivial divisor of $[F]$ lies in the kernel of $\mathrm{Det}$ by estimates for sums over rough ideals in one fiber of $\mathrm{Det}$.

\subsection{The random walk}
The group $\Gamma$ acts properly and cocompactly on the product of the hyperbolic spaces at the split archimedean places and the Bruhat--Tits trees at the finite places of $S$. A random walk on this product combines uniform averaging over balls in the hyperbolic factors with steps in the trees. The weight $\mu_T(\gamma)$ is the value of the kernel of the walk after about $T$ steps between a base point and its image under $\gamma$. The walk drifts linearly, and there are windows of distances, of order $T$, that carry mass at least $T^{-O(1)}$.

Call a finite-dimensional unitary representation of a subgroup $H\subseteq\Gamma$ \emph{$\eta$-displacing} if every generating set of $H$ moves every unit vector by at least $\eta$.

\begin{lemma}\label{lem:walk}
Let $H\subseteq\Gamma$ have index $n$ and let $\sigma$ be an $\eta$-displacing representation of $H$ with $0<\eta\le1$. Then $\norm{\sum_{h\in H}\mu_T(h)\sigma(h)u}\ll\sqrt n\exp(-c\,\eta^2T/n^3)\norm u$.
\end{lemma}

The loss of norm in one step of the walk controls the displacement along generators of $\Gamma$, and a comparison along Schreier generators of $H$ gives the polynomial loss in $n$. A \emph{test} is an event in a finite quotient of $H$ whose indicator is bounded by $\vartheta+f$, where the representations generated by $f$ are $\eta$-displacing. Its preimage has $\mu_T$-mass $O(\vartheta)$ up to an error decaying as in Lemma~\ref{lem:walk}.

\subsection{Supply and criterion}
A quadratic extension that splits at no ramified place of $D$ embeds in $D$~\cite[Proposition~14.6.7]{Voi21}. Twisting one embedding by ideal classes of $L$ and using finiteness of the class set of right $\OO$-ideals gives $\gg h_L$ inequivalent embeddings carrying a fixed multiple of $\OO_L$ into $\OO$. For each, the conjugates of the image of $t$ along the flat of $L$ number $\gg R_L$, so a member whose translation lengths lie in the windows of the walk contributes mass $\gg h_LR_L$ times the density of the walk. Here $h_LR_L\gg\abs{d_L}^{1/2}/\log\abs{d_L}$. Choosing $A$ according to the walk and $c$ divisible by $\mathfrak m$, one obtains:

\begin{proposition}\label{prop:qsupply}
For every $C_1$ there is $C_3$ such that for large $T$ and $N(\mathfrak m)\le T^{C_1}$ the good elements in $\Gamma(\mathfrak m)$ have $\mu_T$-mass at least $T^{-C_3}$.
\end{proposition}

Consequently, for large $X$ and $\kappa=\lceil\sqrt X\rceil$, polynomially many tests on a normal subgroup of index polynomial in $X$, each with $\vartheta\le e^{-c\kappa}$, a quotient of logarithmic size $O(\kappa)$ and $\eta\ge\kappa^{-O(1)}$, cannot cover the good elements of a level of norm polynomial in $X$. One applies Lemma~\ref{lem:walk} with $T$ a sufficiently high power of $X$.

\subsection{Layers}
In the abelian case $b=\operatorname{diag}(\varpi,\varpi^{-1})$ and the rank of $s-1$ on the window at depth $e$ grows exponentially with $e$. The windows at the places of $V$ are combined, and the characters are extended over the preimage of a congruence subgroup $K(\mathfrak m)$. For each coset containing a shallow $s$, the vanishing of $\kappa$ forms $t\mapsto\varphi([s,t])$ is a test with $\vartheta=\ell^{-\kappa}$ and $\eta=1/\ell$.

In the nonabelian case the window is a product of spheres $K_vb^eK_v/K_v$, and a shallow element moves at least half of it. To obtain displacement one shows that in any group between $\Phi^J$ and $\operatorname{Aut}(\Phi)^J$ every element of $\Phi^J$ is a word of length polynomial in $\abs J$ in any generating set, using commutators arranged in a balanced tree; compare~\cite{BS92,Don22}, \cite[Theorem~5.5]{EMST26}. Hence representations without $\Phi^J$-invariant vectors are $\abs J^{-O(1)}$-displacing. The test attached to a permutation $\sigma$ asks for equal orders on $\kappa$ disjoint pairs $(i,\sigma i)$.

\section{Quaternion algebras over \texorpdfstring{$\F_q(T)$}{F_q(T)}}\label{sec:ff}

Let $k=\F_q(T)$ be as in Theorem~\ref{thm:ff}. The proof follows Section~\ref{sec:quat} with $S=\{\infty,P\}$, and we describe only the differences. The hypothesis $q\equiv1\pmod4$ makes $-1$ a square in $k$. The formal statement quantifies over some bound $Q_0$, and the formal proof takes $Q_0=0$.

\runin{Arithmetic.} The class field theory needed over $k$ is developed from the Riemann--Roch theorem: Dirichlet densities of split places, Hasse's norm theorem for cyclic extensions via the Herbrand quotient of $S$-ideles, and the fact that in a Kummer extension of prime degree an element that is a local norm at all places but one is a local norm at the last. In property (b), density of a normal finite-index subgroup $N$ in a congruence subgroup is obtained from commutators $[g,n]$ with a fixed noncentral $n\in N$ and with a conjugate of $n$. In Lemma~\ref{lem:central} the absorbing place is $P$. Canonical lifts of unipotent elements are defined as commutators with a diagonal unit, so the case $\ell=p$ is included and gives the zero symbol.

\runin{Supply.} The family, the detector and the notion of clean pair are as before, with $A$ a power of $P$. The $S$-unit with a new square class is found by a descent on pole orders at $P$ and $\infty$. Brun's sieve over $\F_q[T]$ gives $\gg X/(\log X)^{12}$ clean members in a cell of size $X$. For $L=k(\sqrt F)$ the regulator is the least positive degree of $x$ in a unit $x+y\sqrt F$ with $y\ne0$, and $h_LR_L\gg N(F)^{1/2}/(\deg F+1)$. This follows from Weil's bound, proved by Stepanov's method~\cite{Ste69}, which gives many split primes of one degree, together with a lattice count bounding the number of them in one ideal class.

\runin{The walk.} The walk runs on the product of the Bruhat--Tits trees at $\infty$ and $P$, on which $\Gamma$ acts with finite stabilizers and finitely many orbits. One step is the product of lazy walks averaging over vertices at distance $2$. For large $\tau$ there are displacements $2j_i$, with $q_i^{j_i}$ exponential in $\tau$, that the $\tau$-step walk attains with probability $\gg\tau^{-2}$. For each embedding one takes $R_L$ points on the axis of $L$ in the tree at $\infty$. The mass of good elements of level $\mathfrak m$ is at least $\exp(-C_3(\log N(\mathfrak m)+\log\tau))$ when $\log N(\mathfrak m)\le\varepsilon_1\tau$, and the criterion is used in a form allowing levels and indices of size $\exp(\varepsilon X)$.

\runin{Abelian layers in equal characteristic.} When $\ell=p$ the decomposition into unipotent eigenspaces is unavailable, so all $\ell$ are treated uniformly. The window $Y(n)$ is spanned by the translates of one character under the ball of radius $n$ in $G_v/K_v$. Its dimension grows faster than linearly in $n$, because modulo invariants the module generated by the character is torsion-free of infinite rank over $\F_\ell[b,b^{-1}]$. For shallow $s$, a bounded number of commutators $[s,z]$ with $z\in K_v(1)$ generate $K_v(2)$ modulo any deeper congruence subgroup. It follows that the rank of $s-1$ on $Y(n)$ is a positive proportion of $\dim Y(n)$. The characters extend over the preimage of a whole congruence subgroup, and the rest proceeds as in Section~\ref{sec:quat}.

\section{Cubic division algebras}\label{sec:cubic}

Let $D$ be as in Theorem~\ref{thm:cubic} and $S=\{\infty\}$, so that $\Gamma$ is a cocompact lattice in $\SL_3(\R)$. Good elements come from totally real cubic fields, and the shallow commuting elements are units detected by their square classes. Fields without such units are counted through pairs of quadratic forms.

\subsection{Preliminaries}
For property (a) one follows~\cite[Theorem~9.3]{PR94}. The class of a commutator $[x,y]$ modulo a subgroup containing the commutators of a deep congruence subgroup is unchanged when $x$ and $y$ are multiplied by elements of suitable subfields. A binorm principle for two cubic fields, with both factors close to $1$, supplies such factors, and an element close to $1$ is written as a commutator times a known commutator by choosing a rational point on a quadric.

For property (b), let $N$ be normal of finite index in $G(\Q)$. Since $G(\Q)=N\Gamma$ and $\Gamma$ is finitely generated, the intersection of the $D^\times$-conjugates of $N$ has finite index. Arguing by induction on the index, a minimal step is abelian or yields a finite centerless quotient of $D^\times$. Classically such quotients are excluded using the classification of finite simple groups~\cite{RP96,RSS02,SS02,Rap06}. Here an adaptation of the obstruction argument of Pstr\k{a}gowski~\cite[Section~2]{Pst26} to the commuting graph attaches to the quotient a V-topology on $D$. Its restriction to $\Q$ is $p$-adic or real, and compatibility with multiplication excludes the real place and the split primes.

In Lemma~\ref{lem:central} the torus comes from a cyclic cubic field cut out by a Shanks cubic, inert at the ramified places and split at $v$. The absorbing place is the real place for $\ell=2$ and a prime $\equiv-1\pmod\ell$ otherwise. Once the tame symbols vanish, the same product formula kills the symbol at $v=\ell$.

\subsection{A family of cubic fields}
Fix a set $V$ of $m$ split primes $v\ge7$, an integer $k_0\ge1$ and a modulus $M_0$ prime to $V$. An element $t\in\Gamma$ is good at $v$ if $t\equiv1$ modulo $M_0\prod_{w\in V}w^{k_0}$, the element $(t-1)/v^{k_0}$ has three distinct eigenvalues modulo $v$, and $t$ commutes with some $s\in\Gamma$ that is nonscalar modulo $v$.

Let $N$ be a fixed multiple of this level and of the ramified primes, with $v^{k_0}$ exactly dividing $N$. For integers $P,Q$ put
\[
g(z)=z^3+NPz^2+(P+NQ)z+Q,\quad f(x)=N^3g\Bigl(\frac{x-1}{N}\Bigr)=x^3+bx^2+cx-1.
\]
We take $b$ near $4X$ and $c$ near $3X^2$, so that the roots of $f$ are near $-X$, $-3X$ and $1/(3X^2)$. Fixed residue classes of $(P,Q)$ make $g$ split completely modulo each $v\in V$ and irreducible modulo the ramified primes. The family $\mathcal F_X$ consists of those $f$ in this region and these classes for which a root $u$ of $g$ generates the ring of integers of a totally real non-Galois cubic field $L$. A sieve using Dedekind's criterion, and Schmidt's bound~\cite{Sch95} for the number of cubic fields in the tail, gives $\abs{\mathcal F_X}\gg X^3$.

The group $U$ of norm-one units of $L$ is free of rank two. Call $f$ \emph{bad} if every $s\in U$ is a square modulo every prime above every $v\in V$. Otherwise some $s\in U$ is nonscalar modulo some $v$.

\subsection{Counting bad members}
Let $\lambda(z)=\operatorname{Tr}(z/g'(u))$. To $s\in U$ attach the Gram matrices $(A_s,B_s)$ of the forms $-\lambda(szz')$ and $-\lambda(tszz')$, where $t=1+Nu$. Both are integral symmetric of determinant one and $\det(xA_s-B_s)=f(x)$. Over a field, the $\SL_3$-orbit of the pair determines $s$ modulo squares. This parametrization goes back to Bhargava~\cite{Bha04} and Bhargava and Gross~\cite{BG13}. If $A_s$ and $B_s$ have a common zero over $\Q$ then $s$ is a square, and if their duals do then $s/t$ is a square; these are the distinguished and $\Delta$-distinguished classes of~\cite[Section~2.4]{SSS25}. Every member has some $s\in U$ in neither class.

\begin{proposition}\label{prop:bad}
There is a constant $C_0$, independent of $V$, $k_0$ and $M_0$, such that for large $X$ the number of bad members of $\mathcal F_X$ is at most $C_02^{-m}X^3$ times the density of the residue classes defining $\mathcal F_X$.
\end{proposition}

Shankar, Siad and Swaminathan~\cite{SSS25} count such orbits over $\Z$ with fixed congruence conditions, building on~\cite{BHS20}. The formal proof establishes the upper bound needed here along a related route. Every integral unimodular ternary form is equivalent under $\SL_3(\Z)$ to the identity or to $2xz-y^2$. Writing both forms of a pair in standard position represents the pair by one element $\gamma\in\SL_3(\Z)$. For a bad member $\gamma$ satisfies a congruence condition whose density in $\SL_3(\Z/q)$ drops by a factor $1/2$ for each $v\in V$.

The eigenframes of the pair, seen from the side of $A$ and from the side of $B$, are reduced by integral isometries into dyadic cells of Siegel sets for the orthogonal groups. In each pair of cells $\gamma$ lies in a fixed bounded neighborhood of a translate of $\operatorname{diag}(-\sqrt X,-3\sqrt X,1/(3X))$. When both cells are shallow, the number of such $\gamma$ in residue classes of density $\delta$ is at most $(C\delta+\varepsilon)X^3$, by the decay estimate of Section~\ref{sec:hr} applied on $\SL_3(\Z)\backslash\SL_3(\R)$. This takes the place of effective equidistribution on symmetric varieties~\cite{BO12}. When a cell is deep, one counts integral symmetric matrices of fixed determinant in a skewed box by hand, using that the excluded common zeros keep certain leading entries nonzero; the contribution is $o(X^3)$.

Choosing $m$ large, $\gg X^3$ members of $\mathcal F_X$ are not bad. The constant $m$ is not computed.

\subsection{Supply}
Each field $L$ embeds in $D$. Through right ideals of $\OO$ attached to the ideal classes of $L$ one obtains $\gg h_L$ nonconjugate good elements of $\Gamma$ with characteristic polynomial $f$, each commuting with a fixed odd power of the witness $s$. The measure is that of Section~\ref{sec:hr} with $d_X=\operatorname{diag}(-X,-3X,1/(3X^2))$. Each conjugacy class receives mass $\gg R_LX^{-6}$. Since $h_LR_L\gg d_L^{1/2}(\log d_L)^{-O(1)}$ and $d_L$ is comparable to $X^6$, the good elements have total mass $\gg(\log X)^{-O(1)}$. Proposition~\ref{prop:crit} and Lemma~\ref{lem:moved}, with $\Xi=((\Z/v^l)^\times)^2$ and $b=\operatorname{diag}(v^2,v^{-1},v^{-1})$, complete the proof.

\section{Division algebras of odd degree}\label{sec:odd}

Let $n=2r+1\ge5$ and $D$ be as in Theorem~\ref{thm:odd}, with $S=\{\infty\}$. The plan is that of Section~\ref{sec:cubic}. Put $\Pi=n(n-1)/2$. The new difficulties are the control of abelian quotients of $G(\Q)$, the sieve for nearly maximal orders, and the count in the cusp.

\subsection{Preliminaries}
At places where $D\otimes\Q_v\cong\mathrm M_j(\Delta)$ with $j\ge3$, the group $G_v$ is generated by elementary matrices and is simple modulo its center. Local elements of norm one are products of commutators by the theorem of Nakayama and Matsushima~\cite{NM43}.

For property (a), fix a cyclic extension $F/\Q$ of odd degree $e$, inside a cyclotomic field, that splits $D$. An adaptive multinorm principle, descending towers of cyclic steps of prime degree by repeated use of a binorm principle, shows that commutators of deep elements of $D^\times$ lie in the derived group of a congruence subgroup of $G(\Q)$. A homomorphism $\varphi$ from deep elements of $D^\times$ to an abelian group extends to matrices over $D$ near $1$ through the product of the pivots in Gaussian elimination, and over a field such an extension factors through the determinant. Given $g\in G(\Q)$, one arranges that $L=\Q(g)$ is linearly disjoint from $F$ and writes a suitable modification $d$ of $g$ as $N_{LF/L}(z)$. Evaluating the extension of $\varphi$ at $z$ inside $\mathrm M_e(D)$ in two ways gives $\varphi(d)=\psi(\det z)$ for a Galois-invariant homomorphism $\psi$ on deep elements of $F^\times$. As $\det z$ has norm one, Hilbert's Theorem~90 gives $\varphi(d)=1$. Descent through a cyclic splitting field goes back to Wang~\cite{Wan50} and Platonov~\cite{Pla76}. Property (b) is proved as in Section~\ref{sec:cubic}.

In Lemma~\ref{lem:central} the torus is that of a maximal subfield $\Q(\vartheta)$. Its elements are written $N_{M/\Q(\vartheta)}(d/\sigma d)$, where $M$ contains a Galois closure of $\Q(\vartheta)$ and $\sigma\in\operatorname{Gal}(M/\Q)$.

\subsection{The family and the sieve}
Good elements are defined as before, with primes $v>n$ in $V$. Now $f(x)=N^ng((x-1)/N)$ with $f(0)=-1$ and roots near $Xy_i$, where $(y_1,\dots,y_n)=(-2,-1,0,3,\dots,n-1)$. The $i$-th coefficient varies in an interval of length comparable to $X^i$, so there are about $X^\Pi$ candidates and $\operatorname{disc}f$ is comparable to $X^{2\Pi}$. A member is a candidate for which the index $[\OO_L:\Z[u]]$ has at most $r-1$ prime factors, counted with multiplicity, all larger than $X^{n-1.1}$.

To remove candidates that fail Dedekind's criterion at a prime $q$ below this threshold, one needs that for a repeated factor of degree $d$ and fixed leading coefficients only boundedly many classes of the last $d$ coefficients occur modulo $q^2$. This reduces to showing that a weighted homogeneous map attached to factorizations $h^2k$ has uniformly bounded fibers in large characteristic. Over $\C$ the only point over the origin is the origin, by the Mason--Stothers theorem~\cite{Sto81}. Candidates with $r$ or more prime factors in the index come from fields of discriminant $O(X^{n-1+r/5})$. Every proper subfield of a field of odd degree $n$ has degree at most $l=\lfloor n/3\rfloor$, so $l+1$ independent integers found by Minkowski's second theorem generate the field. This variant of Schmidt's argument~\cite{Sch95} gives $O(Y^{n(n+1)/(4(n-l))})$ fields of discriminant at most $Y$.

\subsection{The count}
A member is bad if every norm-one unit of $\Z[u]$ is a square above all primes of $V$. The units of $\OO_L$ fall into at most $4^{r-1}$ classes within which ratios are squares times units of $\Z[u]$, so $\Z[u]$ has a norm-one unit $s$ with neither $s$ nor $s/t$ a square. The attached pair $(A,B)$ of integral unimodular forms of rank $n$ has the property that neither $B$ nor $AB^{-1}A$ shares an isotropic subspace of dimension $r$ with $A$; compare~\cite{Woo14,BG13,HSV18,Sia20}. The forms of odd rank fall into finitely many classes under $\SL_n(\Z)$, and the density of the congruence condition again drops by $1/2$ per prime of $V$.

The shallow cells are counted as before, in $\SL_n(\Z)$. In a deep cell of the Siegel set of $\SO_A$, with diagonal parameters $\alpha_0\ge\alpha_1\ge\dots\ge1$, one must count admissible integral symmetric matrices $M$ of fixed determinant whose entries satisfy $\abs{M_{ij}}\ll X\sigma_i\sigma_j$ for the corresponding scales $\sigma_i$.

\begin{proposition}\label{prop:cusp}
The number of such matrices, multiplied by the modulus character of the Siegel set, is $O(X^{\Pi+\varepsilon}\alpha_0^{-1/(3r+1)})$.
\end{proposition}

Counting by patterns of vanishing leading minors is the approach of~\cite{SSS25} and of Tang~\cite{Tan26}, who treats several classes of patterns in every dimension and announces forthcoming joint work applying this to unit-monogenized fields. Comparisons of cusp exponents with the Haar measure in every degree, with one determinant free, appear in~\cite[Section~10]{BG13} and~\cite[Section~5.1]{Sia20}. Here matrices are sorted by an involution of $\{1,\dots,n\}$ that records how the radicals of the leading principal blocks evolve: each new index opens a radical direction, closes an earlier one, or leaves the radical unchanged. One counts one index at a time, keeping track of the determinant of a nonsingular principal block, and bounds the number of lattice points in a box on which a linear or quadratic form takes a fixed value modulo $1$. The resulting exponent is majorized and compared with the modulus character one layer of the profile at a time. The comparison closes because irreducibility of $f$ forbids $A^{-1}B$ to preserve a leading coordinate subspace and, when $A$ is split, because the corank of every leading block is less than $r$. In all there are $O(2^{-m}X^\Pi)$ bad members.

\subsection{Supply}
Right ideals of $\OO$ attached to ideal classes of $L$ and to classes modulo the index $c=[\OO_L:\Z[u]]$ give embeddings of total weight $\gg h_Lc$, the weight being the index of the norm-one units carried into $\OO$. Each class receives mass $\gg X^{-2\Pi}R_L$ times its weight. The lower bound for $h_LR_L$ holds for all totally real fields of degree $n$. Following an idea of Kominers~\cite{Kom26}, the determinant method is applied separately to each Frobenius element of the Galois closure that fixes no embedding of $L$. The layers are excluded as in Section~\ref{sec:hr}; in the abelian case a character moved along all $n-1$ axes of the unipotent radical is built one axis at a time. As before, $m$ is not computed.

\section{Definite ternary unitary groups}\label{sec:su3}

Let $E$, $(W,h)$ and $G$ be as in Theorem~\ref{thm:su3}, and $S=\{\infty,p\}$ with $p$ split in $E$. Then $G_p\cong\SL_3(\Q_p)$ and $\Gamma$ is a cocompact lattice in $G_p$. Write $E=\Q(\sqrt{-\delta})$, $N=N_{E/\Q}$, and rescale $h$ so that in an orthogonal basis $e_0,e_1,e_2$ it is $\langle1,b_1,b_2\rangle$ with $b_1,b_2$ positive integers. Stabilizers of different lattices are commensurable, so we may work with the stabilizer $\Gamma$ of $\Z[1/p][\sqrt{-\delta}]^3$.

\subsection{The half-turn and the commuting torus}
Let $c=\operatorname{diag}(1,-1,-1)$ and let $H$ be the stabilizer of $e_0$. Then $H\cong\SL_1(D)$ for the definite quaternion algebra $D=(-\delta,-b_1b_2)_\Q$, and $H$ acts simply transitively on the vectors of a given nonzero length in $e_0^\perp$. The same holds for the special unitary group of every rational plane through $e_0$.

For $g\in G$ put $\zeta(g)=h(ge_0,e_0)$, $\nu(g)=1-N(\zeta(g))$ and $t(g)=gcg^{-1}c^{-1}$. If $\nu(g)\ne0$, the element $t(g)$ preserves the plane $W_g=\langle e_0,ge_0\rangle$ and is the identity on $W_g^\perp$. This is the configuration of two reflections used by Calegari~\cite[Section~4.1]{Cal26}. For $d$ of norm one let $s_g(d)$ act by $d^{-1}$ on $W_g$ and by $d^2$ on $W_g^\perp$. It lies in $G$ and commutes with $t(g)$ and $c$. The invariant $\zeta$ determines the double coset $HgH$. Since $p$ splits in $E$, there is $d_0\in E^\times$ of norm one and infinite order, integral outside $p$. The orthogonal projection onto $W_g^\perp$ has denominator $\nu(g)$, so $s_g(d)$ is integral at a prime $q$ dividing $\nu(g)$ when $d^3\equiv1$ modulo the corresponding power of $q$.

\subsection{Preliminaries}
Strong approximation holds because the closure of $G(\Q)$ contains, at each place, the groups of the coordinate planes and of the rational planes through $e_0$, which generate $G_v$. No local group has a proper subgroup of finite index. At inert places this is deduced from the same fact for the copy of $\SL_2(\Q_v)$ stabilizing an anisotropic vector.

Properties (a) and (b) rest on Kneser's induction step~\cite[Theorem~9.13]{PR94}: a subgroup of $G(\Q)$ normalized by a congruence subgroup defined on a finite set $V\not\ni p$ and containing the deep elements of $H$ contains a congruence subgroup of the same kind. The proof writes every $g$ near a fixed deep point as $ksk^{-1}r$ with $s,r\in H$, finding the vector $ke_0$ by Meyer's theorem and weak approximation on a quaternary quadric. Combined with the corresponding results for $\SL_1(D)$, this gives (a) and (b); the places where $D$ ramifies are removed one at a time because $G_v$ has no proper open subgroup of finite index.

For Lemma~\ref{lem:central} the central extension is pulled back to $H$, and the argument for quaternion algebras, with $p$ as absorbing place, splits it over $H_v$ at almost every place. At a split place a splitting over $\operatorname{diag}(1,\SL_2)$ forces the Steinberg symbol of $\SL_3(\Q_v)$ to vanish. At an inert place $v\ne\ell$ one passes to a Witt basis in which $H_v=\SL_2(\Q_v)$, lifts the Heisenberg unipotent group canonically and the torus by combining the splittings over $H_v$ and $K_v$, and checks the Bruhat relations upstairs. For Lemma~\ref{lem:moving}, $t$ is chosen so that $E[t]$ is a sextic field, and almost strong approximation in $E[t]^\times$ is carried into the torus.

\subsection{Elements over a given invariant}
Fix one good prime $v$ splitting $E$, an integer $k_0\ge1$ and a modulus $M_0$ prime to $v$. An element $g\in\Gamma$ is good at depth $l$ if $t(g)\equiv1\pmod{M_0}$ outside $v$, some $s\in\Gamma$ commutes with $t(g)$, and in an integral frame at $v$ in which $c$ exchanges the first two basis vectors we have $t(g)=\operatorname{diag}(\lambda,\lambda^{-1},1)$ with $\operatorname{ord}_v(\lambda-1)=k_0$ and $s=\operatorname{diag}(a,a,a')$ with $1\le\operatorname{ord}_v(a/a'-1)<l$.

Let $\Lambda_0=v^{k_0}F_1$, where $F_1$ is divisible by $M_0$ and by the finitely many exceptional primes, and $D_0=\Lambda_0^2b_1'$ with $b_1'$ the part of $b_1$ prime to $p$. For large $J$ put $A=p^J$ and consider $\zeta=\xi/A$, where $\xi$ runs over one fixed residue class in $\Z[\sqrt{-\delta}]$ with $N(\xi)\le A^2/4$. The class is chosen so that $M=(A^2-N\xi)/D_0$ is an integer prime to $D_0$ and $p$ and so that $t(g)$ has the required form at $v$.

\begin{lemma}\label{lem:mass}
For each such $\xi$ that is not bad in the sense below there are $M$ elements $g\in\Gamma$ with $\zeta(g)=\xi/A$ lying in distinct double cosets of $\Gamma_H=\Gamma\cap H(\Q)$.
\end{lemma}

\begin{proof}[Sketch of proof]
Identify $e_0^\perp$ with $D$ so that $h$ becomes $b_1\Nrd$. The first column of $g$ is $(\zeta,\sigma z)$ with $\sigma$ a multiple of $\Lambda_0$ and $z\in D$ of reduced norm $n$, equal to $M$ times the $p$-part of $b_1$. Such $z$ exist by Meyer's theorem. For each integer $0\le i<M$, strong approximation for $\SL_1(D)$ gives $z$ lying, at every prime dividing $M$, in the right coset of $\left(\begin{smallmatrix}n&i\\0&1\end{smallmatrix}\right)$. A second element of the same norm is glued in the same way, and an explicit element of $G(\Q)$ built from the two is integral outside $p$.
\end{proof}

The number of double cosets over $\zeta$ is a relative orbital integral in the sense of Jacquet's relative trace formula~\cite{Jac86}; see~\cite[Section~4]{GH14} and, for a torus in a definite quaternion algebra,~\cite[Section~4]{FW09}.

\subsection{Controlling the exponent}
Call a prime $q$ bad if $q\equiv\pm1\pmod{v^j}$, and $\xi$ bad if a bad prime divides $M$. If $\xi$ is not bad, there is an exponent $e$ with $\operatorname{ord}_v e<j$ such that every norm-one element of $E$ integral at the primes dividing $M$ satisfies $x^e\equiv1\pmod M$. Taking $d$ to be the $e$-th power of a fixed power of $d_0$, we get $s=s_g(d)\in\Gamma$ with $\operatorname{ord}_v(d^{-3}-1)<i_0+j$ for a constant $i_0$. Controlling exponents through the prime factors of a modulus goes back to Serre~\cite{Ser70} and Venkataramana~\cite{Ven05}.

\begin{proposition}\label{prop:sieve}
For every $\kappa>0$ one can choose $j=j(J)$ with $v^j=O(J^\kappa)$ so that $\gg A^2$ members $\xi$ of the family are not bad.
\end{proposition}

The number of bad members is $o(A^2)$. For moderately large bad $q$ one counts points of a square of side $R$ on the conic $x^2+\delta y^2\equiv b\pmod q$. An elementary fourth-moment bound, using the action of similarities, gives $\abs{\widehat\chi}^4\le C_0q^3$ for the Fourier coefficients of the conic, and hence $O(R^2/q+q^{3/4})$ points. Reciprocal sums of bad primes are bounded using Brun's sieve. For large bad $q$ one fixes the cofactor $M/q$ and bounds the number of $\xi$ for which $M$ divided by this cofactor is prime and $\equiv\pm1\pmod{v^j}$, again by Brun's sieve. Br\"udern and Soundararajan~\cite{BS20} use a sieve and this switching device to find polynomial values with no prime factor $\equiv1$ modulo a given integer.

\subsection{The measure and the criterion}
The measure $\mu_J$ is that of Section~\ref{sec:hr} with scale $A$ and diagonal element $\operatorname{diag}(p^{-J},1,p^J)$. Every double coset $H_pgH_p$ with $\zeta(g)$ in the family meets the corresponding Cartan double coset. As $\Gamma_H$ is cocompact in $H_p$, each $\Gamma_Hg\Gamma_H$ has an element at bounded distance from the diagonal element and receives mass $\gg A^{-4}$. For decay, take a vector fixed by the integral points of a two-dimensional unipotent subgroup and by integral shears. Its components between nested boxes of the plane are spread over $p^J$ orthogonal sheared copies, and summing along a staircase of boxes gives $O(p^{-J/2})$.

Lemma~\ref{lem:mass} and Proposition~\ref{prop:sieve} give $\gg A^4$ double cosets of good elements, so good elements carry mass $\gg1$. Proposition~\ref{prop:crit} takes the following form: for large $T$ there is a depth $l>k_0$ with $v^l\ge C_3T$ such that the good elements at depth $l$ are not covered by a set of relative size $e^{-T}$ in any finite quotient $Q$ with $\log\abs Q$ bounded by a given polynomial in $v^l$. The layers are then excluded as at the end of Section~\ref{sec:hr}.

\section{Division algebras of degree six}\label{sec:sl3h}

Let $D$ be as in Theorem~\ref{thm:sl3h}. We first take $S=\{\infty\}$, so that $\Gamma=\{g\in\OO:\Nrd g=1\}$ is a cocompact lattice in $\SL_3(\HH)$. Here a central quotient of $C$ of order $2$ may exist. Let $C_0$ be the closure of $[C,\Gh]$. We show $C_0=1$ and then deduce the theorem for general $S$.

\subsection{Preliminaries}
Properties (a) and (b) are proved as in Section~\ref{sec:odd}, using a totally complex cyclic splitting field inside a cyclotomic field of $6$-power conductor. The multinorm principle now concerns positive rationals, and for steps of degree $2$ the first step adjoins $\sqrt{-1}$, so that only this step needs positivity. Property (a) is also proved for characters of prime order when the congruence subgroup is defined on any finite set containing the anisotropic places.

\begin{lemma}\label{lem:meta}
Every central quotient of $C$ has order at most $2$. It is trivial if the corresponding extension splits over $G_v$ for some prime $v$ at which $G$ is isotropic.
\end{lemma}

To kill $c_v$ one fixes an isotropic absorbing place $w$ over which the extension splits and a maximal subfield $L=\Q(\vartheta)$ that splits completely at $v$ and whose local factors at $w$ all generate one unramified extension of degree $d<6$. Pairing two elements of norm one can fail when $\ell=2$ and $d=3$, and no real absorbing place is available. Instead one pairs an arbitrary $\alpha\in L^\times$ with $b\in L^\times$ of norm one. For conjugation $\tau$ by $\alpha$, the cover $\{(e,e'):\tau\theta(e)=\theta(e')\}$ modulo the diagonal kernel has a canonical local splitting at each split place, which differs from $(e,e)$ on $b$ by $\sum_ic_v(\alpha_i,b_i)$. These shifts sum to zero. The valuation of the relevant Kummer element at a place above $w$ can be made prime to $\ell$, and reciprocity kills $c_v$.

For odd $\ell$ the absorbing place is a good prime $w\not\equiv1\pmod\ell$. So only $\ell=2$ survives. At a split prime $v\equiv3\pmod4$, the commutator $z$ of lifts of the diagonal elements attached to $v$ and to $-1$ is detected by every surviving character. Repeating the argument on $C/(N\cup zN)$ with $v$ absorbing gives $C=N\cup zN$.

For Lemma~\ref{lem:moving} we need the stronger conclusion that the set $W$ of split places fixing a noncentral quotient has upper Dirichlet density zero. The argument follows Rapinchuk~\cite{Rap26}. Near each point of $C$ one chooses elements $t\in\Gamma$ generating pairwise linearly disjoint fields. By a second moment argument, if $W$ had positive upper density, one of these fields would have positive upper density of degree-one places above $W$, and in its torus every $B!$-th power can be approximated outside $W$. Consequently, for every $A_0$, at least $A_0\log Y$ split primes below $Y$ in any fixed coprime progression move $C/N$ when $Y$ is large.

\subsection{The involution and its invariant}
Choose a negative integer $r$ such that $k_0=\Q(\sqrt r)$ ramifies at the primes where $D$ does not split and at the primes dividing $60$, and choose $\iota\in\OO$ with $\iota^2=r$. Let $c$ be conjugation by $\iota$, an involution of $G$. The centralizer $D'$ of $\iota$ is a cubic division algebra over $k_0$; let $\Gamma_Z$ be the centralizer of $\iota$ in $\Gamma$.

For $g\in G$ put $t(g)=g\,\iota g^{-1}\iota^{-1}$ and $h(g)=(2+t(g)+t(g)^{-1})/4$. Then $h(g)$ commutes with $\iota$ and $g\iota g^{-1}$. If $h(g)$ generates a cubic field $L$, then $t(g)$ lies in the quaternion algebra over $L$ centralizing $L$, and elements of $L$ commute with $t(g)$ and $\iota$. The invariant $h$ determines $g$ up to left and right multiplication by $D'^\times$. In the model $g=a+j$, with $a\in L(\sqrt r)$ of norm $h$ and $j$ anticommuting with $\iota$ and $j^2=h-1$, one has $t(g)=2h-1+2aj$. This construction comes from the literature on the Margulis--Platonov conjecture~\cite{Tom92}, and the same invariant appears in~\cite[Section~7.5]{OAI26}. In this section the role of the shallow element $s$ is played by a unit $\varepsilon$ of $L$.

\subsection{The family and double cosets}
Put $H=X^2$ and consider cubics $f(z)=z^3-az^2+bz-c'$ with $a\approx2H$, $b\approx2H^2$ and $c'\approx-H^2$. A root $w$ of $f$ will give $h=1+w$. The real root of $h$ is near $1/2$ and the complex roots are near $(1\pm i)H$, so that $g$ has singular values near $(X,1,1/X)$ in $\SL_3(\HH)$.

For each level one fixes a finite set $V$ of primes, with product $m_0$, and one residue class of cubics modulo a fixed integer supported on $V$ and on finitely many auxiliary primes. On $V$ we have $w=m_0^{\nu}u$ with $u$ a root of a cubic inert on $V$. The members of the family are the cubics of this class and box for which the cofactors of $\abs{N(w)}$ and $\abs{N(1+w)}$, after removing fixed factors supported on that modulus, are primes and the index $[\OO_L:\Z[w]]$ is supported on the modulus. A sieve using the prime number theorem in fixed progressions, an upper bound sieve of Selberg type, Dedekind's criterion and Schmidt's bound~\cite{Sch95} gives $\gg H^5/(\log H)^2$ members.

Over each member there is a global model $g_0=a+j$ with $h(g_0)=1+w$. One embeds a root in $D'$ and moves it close to a fixed reference root on $V$ by an explicit intertwiner. Outside $V$ every prime factor of $N(w)$ and $N(1+w)$ splits in $k_0$, except possibly one prime dividing exactly once. By the product formula and Hasse's norm theorem $1+w$ and $w/\beta$ are norms from $L(\sqrt r)$, where $\beta$ is the square of an element anticommuting with $\iota$.

\begin{proposition}\label{prop:dcos}
There is a finite class group $\mathrm{Cl}$, depending only on the level, such that for every member and every norm-one unit $\varepsilon$ of $L$ there are at least $h_L/\abs{\mathrm{Cl}}$ elements $g\in\Gamma$ in distinct double cosets of $\Gamma_Z$, with $g$ and $t(g)$ congruent to $1$ modulo the level and with $\varepsilon$ carried into $\Gamma$.
\end{proposition}

Outside $V$ one takes a right $\OO_v$-ideal generated by $R+Raj$ with $R=\OO_L+\OO_L\iota$. It and its translate by $g_0^{-1}$ have generators $x_v,y_v\in D_v'^\times$. By a form of Eichler's theorem, families of such local elements modulo $D'^\times$ and local units are classified by the classes of their reduced norms in $\mathrm{Cl}$. The classes are corrected at auxiliary primes, and global representatives $\xi,\eta$ give $g=\xi^{-1}g_0\eta$. Translating both families by generators of ideals of $L$ and keeping the largest fiber of the total class gives the bound.

\subsection{Counting undetected members}
Because the family is thin by a power of $\log X$, a fixed number of test primes does not suffice. Test primes are primes $v>1000$ with $v\equiv1\pmod4$, and no condition at them is imposed on the family. A cubic is generic at $v$ if it has three distinct roots $w_i$ modulo $v$ with $1+w_i=(\lambda_i+2+\lambda_i^{-1})/4$ and $\lambda_i^2\ne1$, and both a square and a nonsquare occur among the $\lambda_i$. Then $t$ has six distinct eigenvalues modulo $v$ and no power of $t$ is $-1$ modulo $v$. The prime $v$ detects $f$ if $f$ is generic at $v$ and some norm-one unit of $L$ is a nonsquare above $v$.

For the fundamental unit $\varepsilon$, the form $-\operatorname{Tr}(\varepsilon zz'/f'(w))$ on $m_0^\nu\OO_L$ is integral, unimodular and indefinite, hence equivalent to $2xz-y^2$, and multiplication by $w$ becomes a self-adjoint operator for that form~\cite{BG13,BHS20}. At least $v^6/2000$ residues of such operators modulo $v$ are detecting.

\begin{proposition}\label{prop:undet}
Fix $j$. Let $V'$ be a set of test primes at most $\log X$ with product at most $X^{1/1000}$. For large $X$ the number of members detected by no prime of $V'$ is $O\bigl(X^{10}((1999/2000)^{\abs{V'}}+(\log X)^{-j})\bigr)$.
\end{proposition}

Each operator is shifted by the integers $0\le\kappa<H$, which fills out the six-dimensional space of operators, and the shift is recovered from the real eigenvalue. The eigenframes are reduced into dyadic cells of a Siegel set, and $2^k$ unipotent translates are counted in the $k$-th cell. In each cell the points are grouped into cubes. Where the gradient of the real eigenvalue is badly approximable, a Fej\'er kernel bounds the number of points whose real eigenvalue lies in a fixed arc modulo $1$; the remaining points lie in slabs attached to finitely many rational approximations of the gradient.

\subsection{The measure and the criterion}
The measure is that of Section~\ref{sec:hr} with $d_X=\operatorname{diag}(X,1,1/X)$. For each cubic in the box there is a model element of $\SL_3(\HH)$ at bounded distance from $d_X$ commuting with the line $\operatorname{diag}(e^l,e^{-2l},e^l)$. The stabilizer of a double coset lies in the units of $L$ and acts along this line with period $R_L/2$, so each double coset receives mass $\gg R_LX^{-16}$. As in Section~\ref{sec:su3} this is related to the geometric side of the relative trace formula~\cite{Jac86,GH14}.

An element $g\in\Gamma$ is good at $v$ if some element of its double coset and $t(g)$ are congruent to $1$ modulo the level and $t(g)$ commutes with some $\varepsilon\in\Gamma_Z$ such that, in every integral model at $v$, $t(g)$ and $\varepsilon$ are simultaneously diagonal with the properties just described. Given $T$, choose $\log X$ a suitable power of $T$ and a number of moving test primes up to $T$ proportional to $\log T$. At least half the members are detected, and good elements carry mass $\gg(\log X)^{-O(1)}$. Proposition~\ref{prop:crit} then provides a moving test prime $v\le T^2$.

\subsection{Layers below the central quotient}
Conjugation by $\iota$ extends to $\Gh$ and fixes $C/C_0$. We work with the extension $\Gh\rtimes\langle c\rangle\to(\Gh/C_0)\rtimes\langle c\rangle$ and over the $c$-stable subgroup $\Gamma\cap c(\Gamma)$. The extension $\Gh/C_0\to G(\A_S)$ has an equivariant splitting over some congruence subgroup. If one element of a double coset lies in that subgroup, then for every $g$ in the double coset the image of $t(g)$ in $\Gh/C_0$ is given by this splitting.

At a test prime $v$, coordinates on $\SL_6(\Q_v)$ are grouped into three planes. The window at scale $e$ is obtained by translating one fixed vector or point by $\operatorname{diag}(v^{4e},v^{4e},v^{-2e},\dots,v^{-2e})$, and the unipotent radical acts through $2\times4$ matrices modulo $v^{6e}$. One finds at least $v^{3e}/16$ points $y$ for which the $\langle t\rangle$-orbits of $y$, $cy$, $\varepsilon y$ and $c\varepsilon y$ are distinct. Lemma~\ref{lem:moved} applies in the form for commutators, and gives $C_0=1$.

\subsection{Duality and general $S$}
The metaplectic kernel $M(S,G)$ is the kernel of restriction from continuous $H^2(G(\A_S),\R/\Z)$ to abstract $H^2(G(\Q),\R/\Z)$. Consider continuous maps $\chi\colon\Gh\to\R/\Z$ with $\chi(ze)=\chi(z)+\chi(e)$ for $z\in C$. The defect of $\chi$ descends to a cocycle on $G(\A_S)$ that is a coboundary on $G(\Q)$. Every continuous character of $C$ extends to such a $\chi$, and the class vanishes exactly when $\chi$ vanishes on $C$. Conversely, a cocycle in $M(S,G)$ is trivialized on a small compact open subgroup by averaging. Its trivialization on $G(\Q)$ restricts to a character of a congruence subgroup of $\Gamma$, which has finite image by the decay estimate, and extends to such a $\chi$.

For larger $S$ the completion receives a map from the completion for $\{\infty\}$, along which centrality passes. For $v\in S$ other than $\infty$, the preimage in $C$ of the derived subgroup of $\CS$ defines a central quotient whose extension splits over $v$. By Lemma~\ref{lem:meta}, $\CS$ equals its derived subgroup and, being central, is trivial. Pulling back a class of $M(S,G)$ gives a character of the same kind, so $M(S,G)$ is trivial too.

\appendix
\section{The Lean formalizations}\label{app:lean}

\subsection{The six developments}
Each of Theorems~\ref{thm:quat}--\ref{thm:sl3h} is proved in a separate Lean~4 development, available at the commit cited in~\cite{Repo1,Repo2,Repo3,Repo4,Repo5,Repo6}, in the order of the theorems. All six use Lean v4.36.0, Mathlib at commit \texttt{fc4f59e577\allowbreak{}feb1a49566\allowbreak{}71bc04ac18\allowbreak{}aaaf8cd842} and the Tau Ceti library~\cite{TauCeti} at commit \texttt{d91980bdc2\allowbreak{}55e6e50506\allowbreak{}be147ad9bc\allowbreak{}b88eb9fcc0}. Table~\ref{tab:lean} gives their sizes.

In each development the file \lean{Challenge.\allowbreak{}lean} contains the definitions and the statement of one theorem and imports only Mathlib. The proof is in \lean{Solution.\allowbreak{}lean} and in the modules under the directory named in Table~\ref{tab:lean}. The files \lean{README.\allowbreak{}md} and \lean{PROOF.\allowbreak{}md} describe the development and its argument. Because the developments are large, only their statements, the six files \lean{Challenge.\allowbreak{}lean}, accompany this paper as ancillary files under \lean{anc/\allowbreak{}lean}, each in a directory of its own. The full proofs are at the cited commits.

\begin{table}[htbp]
\caption{The six formal developments. The numbers of files and lines of Lean include \lean{Challenge.\allowbreak{}lean} and \lean{Solution.\allowbreak{}lean} and exclude the modules of the Tau Ceti library, which are counted in the last column.}\label{tab:lean}
\centering\small
\begin{tabular}{@{}lllrrr@{}}
\toprule
Theorem & Source & Directory & Files & Lines & Tau Ceti \\
\midrule
\ref{thm:quat} & \cite{Repo1} & \lean{QuaternionKernel} & 421 & 89,868 & 1,078 \\
\ref{thm:ff} & \cite{Repo2} & \lean{FunctionFieldKernel} & 337 & 80,140 & dependency \\
\ref{thm:cubic} & \cite{Repo3} & \lean{CubicKernel} & 305 & 65,618 & 1,135 \\
\ref{thm:odd} & \cite{Repo4} & \lean{OddDegreeKernel} & 368 & 88,992 & 1,338 \\
\ref{thm:su3} & \cite{Repo5} & \lean{TernaryKernel} & 381 & 88,816 & 1,091 \\
\ref{thm:sl3h} & \cite{Repo6} & \lean{DegreeSixKernel} & 455 & 110,645 & 1,569 \\
\bottomrule
\end{tabular}
\end{table}

The verification script \lean{scripts/\allowbreak{}verify.\allowbreak{}sh} supplied with each development confirms that all dependencies are at their pinned commits, builds the project and runs \lean{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Classical.\allowbreak{}choice} and \lean{Quot.\allowbreak{}sound}. In the default mode of the script, which was used for all six developments on 1 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}. The option \lean{-{}-full} runs \lean{lake comparator -{}-paranoid}, which uses every kernel bundled with Lean.

Before packaging, on the same day, each proof in its earlier form was matched against its statement with the comparator and accepted by the independent kernels con-ron, nanoda, lean4lean and con-leche and by Lean's own checker in its paranoid mode. For each development it was proved in Lean that the statement now compared is equivalent to the one compared then.

Each development has a module \lean{Sanity} with further checks on the definitions. It is built with the project and lies outside the comparison.

\subsection{The formal statements}
In every formal statement the set of places is recorded by its finite part, the archimedean places, or the place $\infty$ of $\F_q(T)$, being included implicitly. Membership in $\OO_S$ or $\Lambda[1/p]$ is expressed by clearing denominators supported on $S$.

\runin{Quaternion algebras.} For Theorems~\ref{thm:quat} and~\ref{thm:ff} the algebra $D$ is given by a presentation $(a,b)_k$. The adelic group $G(\A_S)$, the completion $\Gh$ and the map $\theta$ are characterized by their properties in the structure \lean{Completion}, and the conclusion is asserted for every structure with these properties. The formal statement also asserts that such a structure exists for every admissible $S$ and is unique up to isomorphism over $G(k)$ and $G(\A_S)$; that every four-dimensional central division algebra over $k$ has a presentation $(a,b)_k$ and that every such algebra has a maximal order; and that $\Gamma_S$ has a proper subgroup of finite index while all its principal congruence subgroups are infinite. For Theorem~\ref{thm:quat} it asserts the existence of an instance of each of seven configurations of places and of some instance over every number field. For Theorem~\ref{thm:ff} it asserts, over each field considered, that every monic irreducible polynomial generates a finite place and that instances with one and with two finite places exist, and for each odd $p$ the existence of arbitrarily large fields with $q\equiv1\pmod4$. The bound $Q_0$ is existentially quantified in the statement and is taken to be $0$ in the proof (\lean{KernelCore.\allowbreak{}Bridge.\allowbreak{}conclusion}).

\runin{The other four cases.} For Theorems~\ref{thm:cubic}, \ref{thm:odd} and~\ref{thm:sl3h} the degree of $D$ is expressed through its dimension over $\Q$, and the reduced norm is the determinant under a homomorphism from $D$ to matrices over an algebraic closure of $\Q$. The group $G(\A_S)$ consists of the elements of reduced norm one in $\A_S\otimes D$. The statement asserts that such a homomorphism and a maximal order exist, and quantifies over all choices of both. For Theorem~\ref{thm:su3} the field $E$ is called $K$, the space $W$ is $E^3$ and $h$ is given by its Gram matrix; definiteness means that the rational numbers $h(x,x)$ for $x\ne0$ are all positive or all negative, and a prime $p$ splits in $E$ if $E$ embeds in $\Q_p$.

In these four cases $\Gh$ is constructed as the closure of the diagonal image of $G(\Q)$ in the product of $G(\A_S)$ with the group of permutations of the cosets of all finite-index subgroups of the $S$-arithmetic group. The formal statements include that the topology induced on $G(\Q)$ has the finite-index subgroups as a basis of neighborhoods of $1$ and that $\theta$ is surjective. Each also asserts that at least one instance exists. The same construction of $\Gh$ is used inside the proofs of Theorems~\ref{thm:quat} and~\ref{thm:ff}. Its idea is taken from the repository accompanying~\cite{Cal26}, from which no code was taken.

For Theorem~\ref{thm:sl3h}, $M(S,G)$ is the kernel of the restriction map from $H^2(G(\A_S),\R/\Z)$, computed with continuous cochains, to the abstract cohomology $H^2(G(\Q),\R/\Z)$. Prasad and Rapinchuk use measurable cochains and recall that, by results of Wigner, the two agree when $S$ contains the archimedean places~\cite[Section~3.2]{PR10}. In the formal statement $M(S,G)$ carries the discrete topology, and $\CS$ is isomorphic as a topological group to its Pontryagin dual.

\subsection{Correspondence with the Lean declarations}
Table~\ref{tab:corr} lists, for each numbered statement, the Lean declarations that prove or define it in the development of the theorem given in the second column. In the rows for Theorems~\ref{thm:quat} and~\ref{thm:cubic} the prefixes \lean{QuaternionKernel} and \lean{CubicKernel} are omitted where they occur. The ancillary file \lean{anc/\allowbreak{}correspondence.\allowbreak{}csv} gives full names, files, line numbers and commits, together with the propositions that these declarations prove. There \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, and \emph{composition} that the fact follows from the listed declarations by elementary steps.

{\small
\begin{longtable}{@{}ll>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:corr}\\
\toprule
Paper & Case & Lean declarations \\
\midrule
\endfirsthead
\toprule
Paper & Case & Lean declarations \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:quat} & \ref{thm:quat} & \lean{congruence\_\allowbreak{}subgroup\_\allowbreak{}property}, \lean{Inputs.\allowbreak{}conclusion} \\
\addlinespace[2pt]
Theorem~\ref{thm:ff} & \ref{thm:ff} & \lean{FunctionFieldKernel.\allowbreak{}congruence\_\allowbreak{}subgroup\_\allowbreak{}property}, \lean{Inputs.\allowbreak{}Assembly.\allowbreak{}main} \\
\addlinespace[2pt]
Theorem~\ref{thm:cubic} & \ref{thm:cubic} & \lean{congruence\_\allowbreak{}subgroup\_\allowbreak{}property}, \lean{Core.\allowbreak{}asm} \\
\addlinespace[2pt]
Theorem~\ref{thm:odd} & \ref{thm:odd} & \lean{OddDegreeKernel.\allowbreak{}congruence\_\allowbreak{}subgroup\_\allowbreak{}property}, \lean{Inputs.\allowbreak{}main} \\
\addlinespace[2pt]
Theorem~\ref{thm:su3} & \ref{thm:su3} & \lean{TernaryKernel.\allowbreak{}congruence\_\allowbreak{}subgroup\_\allowbreak{}property}, \lean{CoreLib.\allowbreak{}main} \\
\addlinespace[2pt]
Theorem~\ref{thm:sl3h} & \ref{thm:sl3h} & \lean{DegreeSixKernel.\allowbreak{}finite\_\allowbreak{}congruence\_\allowbreak{}kernel}, \lean{KernelCore.\allowbreak{}solved\_\allowbreak{}of} \\
\addlinespace[2pt]
Lemma~\ref{lem:central} & \ref{thm:quat} & \lean{Metaplectic.\allowbreak{}main} \\
 & \ref{thm:ff} & \lean{Metaplectic.\allowbreak{}noCentral} \\
 & \ref{thm:cubic} & \lean{Layers.\allowbreak{}noCentral} \\
 & \ref{thm:odd} & \lean{CoverPart.\allowbreak{}noCentral} \\
 & \ref{thm:su3} & \lean{CoreLib.\allowbreak{}NC.\allowbreak{}noCentral\_\allowbreak{}of} \\
\addlinespace[2pt]
Lemma~\ref{lem:moving} & \ref{thm:quat} & \lean{Inputs.\allowbreak{}Asm.\allowbreak{}movingSet} (step hinf), \lean{Centrality.\allowbreak{}main} \\
 & \ref{thm:ff} & \lean{Inputs.\allowbreak{}Quadratic.\allowbreak{}movingSet} (step hinf), \lean{Centrality.\allowbreak{}main} \\
 & \ref{thm:cubic} & \lean{Core.\allowbreak{}Mv.\allowbreak{}moving} \\
 & \ref{thm:odd} & \lean{CountPart.\allowbreak{}moving} \\
 & \ref{thm:su3} & \lean{TorusLib.\allowbreak{}moving} \\
 & \ref{thm:sl3h} & \lean{LatticeDecay.\allowbreak{}Dn.\allowbreak{}central\_\allowbreak{}of\_\allowbreak{}dense}, \lean{LatticeDecay.\allowbreak{}density} \\
\addlinespace[2pt]
Definition~\ref{def:good} & \ref{thm:quat} & \lean{GoodSet}, \lean{Shallow} \\
 & \ref{thm:ff} & \lean{KernelCore.\allowbreak{}GoodSet}, \lean{KernelCore.\allowbreak{}Shallow} \\
 & \ref{thm:cubic} & \lean{Core.\allowbreak{}Datum.\allowbreak{}Good} \\
 & \ref{thm:odd} & \lean{Inputs.\allowbreak{}Datum.\allowbreak{}Good} \\
 & \ref{thm:su3} & \lean{CoreLib.\allowbreak{}Datum.\allowbreak{}Good} \\
 & \ref{thm:sl3h} & \lean{KernelCore.\allowbreak{}Invol.\allowbreak{}Good} \\
\addlinespace[2pt]
Proposition~\ref{prop:crit} & \ref{thm:quat} & \lean{Criterion.\allowbreak{}Decay.\allowbreak{}noCover} \\
 & \ref{thm:ff} & \lean{Layers.\allowbreak{}noCover} \\
 & \ref{thm:cubic} & \lean{Arith.\allowbreak{}Sup.\allowbreak{}noCover\_\allowbreak{}of\_\allowbreak{}mass} \\
 & \ref{thm:odd} & \lean{LayerPart.\allowbreak{}Sup.\allowbreak{}noCover\_\allowbreak{}of\_\allowbreak{}mass} \\
 & \ref{thm:su3} & \lean{ShellLib.\allowbreak{}Sup.\allowbreak{}supply\_\allowbreak{}abs} \\
 & \ref{thm:sl3h} & \lean{CubicSupply.\allowbreak{}Sup.\allowbreak{}noCover\_\allowbreak{}of\_\allowbreak{}mass} \\
\addlinespace[2pt]
Lemma~\ref{lem:moved} & \ref{thm:cubic} & \lean{Layers.\allowbreak{}AB.\allowbreak{}CQ.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}le}, \lean{Layers.\allowbreak{}Mono.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}le\_\allowbreak{}rho} \\
 & \ref{thm:odd} & \lean{LayerPart.\allowbreak{}AB.\allowbreak{}CQ.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}le}, \lean{LayerPart.\allowbreak{}NA.\allowbreak{}Mono.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}le\_\allowbreak{}rho} \\
 & \ref{thm:su3} & \lean{LayerLib.\allowbreak{}AB.\allowbreak{}CQ.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}le}, \lean{LayerLib.\allowbreak{}Mono.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}quad} \\
 & \ref{thm:sl3h} & \lean{LayerExclusion.\allowbreak{}AB.\allowbreak{}CQ.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}le}, \lean{LayerExclusion.\allowbreak{}L.\allowbreak{}Mono.\allowbreak{}card\_\allowbreak{}commSet\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}quad} \\
\addlinespace[2pt]
Lemma~\ref{lem:clean} & \ref{thm:quat} & \lean{Squares.\allowbreak{}Fam.\allowbreak{}lemma5\_\allowbreak{}pow}, \lean{Squares.\allowbreak{}shallowUnit} \\
\addlinespace[2pt]
Lemma~\ref{lem:walk} & \ref{thm:quat} & \lean{Criterion.\allowbreak{}Kern.\allowbreak{}decay}, \lean{Criterion.\allowbreak{}nonempty\_\allowbreak{}walkSys} \\
\addlinespace[2pt]
Proposition~\ref{prop:qsupply} & \ref{thm:quat} & \lean{Mass.\allowbreak{}supplyFor} \\
\addlinespace[2pt]
Proposition~\ref{prop:bad} & \ref{thm:cubic} & \lean{Forms.\allowbreak{}badOf}, \lean{Arith.\allowbreak{}encode} \\
\addlinespace[2pt]
Proposition~\ref{prop:cusp} & \ref{thm:odd} & \lean{CountPart.\allowbreak{}cuspCount}, \lean{CountPart.\allowbreak{}Cusp.\allowbreak{}theta} \\
\addlinespace[2pt]
Lemma~\ref{lem:mass} & \ref{thm:su3} & \lean{OrbitLib.\allowbreak{}Mem.\allowbreak{}exists\_\allowbreak{}many} \\
\addlinespace[2pt]
Proposition~\ref{prop:sieve} & \ref{thm:su3} & \lean{PlaneLib.\allowbreak{}count}, \lean{PlaneLib.\allowbreak{}Conic.\allowbreak{}bad\_\allowbreak{}small} \\
\addlinespace[2pt]
Lemma~\ref{lem:meta} & \ref{thm:sl3h} & \lean{CountCover.\allowbreak{}metaBound} \\
\addlinespace[2pt]
Proposition~\ref{prop:dcos} & \ref{thm:sl3h} & \lean{KernelCore.\allowbreak{}orbits}, \lean{CubicSupply.\allowbreak{}Ob.\allowbreak{}exists\_\allowbreak{}many} \\
\addlinespace[2pt]
Proposition~\ref{prop:undet} & \ref{thm:sl3h} & \lean{CountCover.\allowbreak{}badBound} \\
\end{longtable}
}

Inside each development the intermediate results are stated for a minimal set $S$ and for a completion described by its properties. Most of them take other intermediate results as hypotheses, which are discharged when the main theorem is assembled. Numbered lemmas, propositions and sections in comments of the code refer to other sources or to the drafts from which the proofs were formalized, whose numbering the files \lean{README.\allowbreak{}md} and \lean{PROOF.\allowbreak{}md} of the development explain. They do not refer to this paper.

\subsection{Differences from the text}
The statements of Section~\ref{sec:method} describe in a common language steps that each development proves in its own form. The main differences are these.
\begin{itemize}
\item Lemma~\ref{lem:moving}. For Theorems~\ref{thm:quat} and~\ref{thm:ff} the infinitude in every Frobenius class is an inner step of the proof that an admissible set of moving places exists. For Theorem~\ref{thm:sl3h} one declaration shows that $C/N$ is central if the places fixing it have positive upper Dirichlet density, and the statement passed on to the rest of the proof is the consequence about coprime progressions given in Section~\ref{sec:sl3h}.
\item Proposition~\ref{prop:crit}. For Theorems~\ref{thm:cubic}, \ref{thm:odd} and~\ref{thm:sl3h} the hypothesis concerns the sum of the masses of the sets $\mathrm{Good}_v$, $C_2$ is a natural number, and the proof takes $\log X$ equal to a constant times $T^{\lceil C_3\rceil+1}$. For Theorem~\ref{thm:sl3h} the set of places depends on $T$ and $v\le T^2$. For Theorem~\ref{thm:su3} there is one place $v$, the mass is bounded below by a constant and the form described in Section~\ref{sec:su3} is used. For quaternion algebras the criterion concerns several tests in small quotients of a normal subgroup, as described in Sections~\ref{sec:quat} and~\ref{sec:ff}.
\item Lemma~\ref{lem:moved}. Part (i) is proved in the dual form $\abs{\mathcal S(g,h)}\,\ell^k\le\abs B$, given $k$ characters in $Y^t$ whose images under the operator are jointly surjective. In part (ii) the pairs of orbits are given explicitly, and $s$ carries the first orbit of each pair to the second. For Theorems~\ref{thm:su3} and~\ref{thm:sl3h} both parts take the form for commutators described after the lemma.
\end{itemize}
For the remaining statements the differences are these.
\begin{itemize}
\item Lemma~\ref{lem:clean}. Every $v\in V$ is assumed to divide $c$ and to split in $L$. Shallowness means that $\operatorname{tr}(s)^2-4$ is a unit and a square at $v$. The statement passed on to the rest of the proof produces an element of $\OO_{k,S}+m_0\OO_{L,S}$ for a fixed $m_0$, obtained as a fixed odd power of the witness.
\item Lemma~\ref{lem:walk} is proved for the kernel of an abstract walk with a positive lower bound on its values at bounded distance, and the walk of Section~\ref{sec:quat} is an instance.
\item Proposition~\ref{prop:qsupply}. The statement passed on to the rest of the proof assumes $C_1\ge1$, which implies the case $C_1<1$.
\item Proposition~\ref{prop:bad}. The statement passed on to the rest of the proof has some fixed factor $\theta<1$ in place of $1/2$, and the encoding of pairs of forms supplies $\theta=1/2$. The density is $N^{-5}$ divided by the square of the product of the primes dividing $N$.
\item Proposition~\ref{prop:cusp}. The statement passed on to the rest of the proof has some exponent $\theta>0$ in place of $1/(3r+1)$, and the proof supplies $1/(3r+1)$. It concerns a standard form $A$ with $\nu$ hyperbolic planes, $1\le\nu\le r$, and a fixed nonzero determinant.
\item Lemma~\ref{lem:mass}. The elements produced are good at depth $i_0+j$.
\item Proposition~\ref{prop:dcos}. The statement passed on to the rest of the proof has some constant $\kappa>0$ in place of $1/\abs{\mathrm{Cl}}$ and holds for large $X$. The proof supplies $\kappa=1/\abs{\mathrm{Cl}}$.
\item Proposition~\ref{prop:undet}. The statement passed on to the rest of the proof has some factor $\theta<1$ in place of $1999/2000$, and the proof supplies $1999/2000$. The test primes may not divide the modulus of the family or the further primes at which the sieve imposes conditions.
\end{itemize}

\subsection{Scope of the formal verification}
Only the statements of Theorems~\ref{thm:quat}--\ref{thm:sl3h}, together with the auxiliary assertions listed above, are compared with the proofs. The lemmas and propositions of Sections~\ref{sec:quat}--\ref{sec:sl3h} summarize intermediate results of the individual developments. The historical remarks and the comparisons with other work lie outside the formalization. For Ihara's problem, only subgroups of finite index, maximal orders and primes $p$ at which $D$ splits are covered. More generally, the statements for division algebras concern maximal orders, and none of the proofs bounds the level of the congruence subgroup inside a given subgroup of finite index.

\subsection{External libraries and shared code}
All six developments use the Tau Ceti library~\cite{TauCeti} for class field theory, the Brauer group, function fields, Bochner's theorem and estimates on primes. The development for Theorem~\ref{thm:ff} uses it unmodified as a dependency. The other five include the modules they need, and in these one proof step of that library was replaced so that the proofs could be checked again from an export; no statement or definition was changed. The developments for Theorems~\ref{thm:cubic}--\ref{thm:sl3h} adapt code for the Hasse--Minkowski theorem and Hilbert symbols from~\cite{Atlas}. Those for Theorems~\ref{thm:ff}, \ref{thm:cubic}, \ref{thm:odd} and~\ref{thm:sl3h} adapt code from~\cite{GLN} on Herbrand quotients and Euler products, on cyclic algebras, simple algebras, reduced norms and traces and Wang's theorem, and on the Mautner phenomenon. The determinant method in the developments for Theorems~\ref{thm:quat}, \ref{thm:cubic}, \ref{thm:odd} and~\ref{thm:sl3h} adapts code from~\cite{Mur26}, which follows~\cite{Tenth26}; the attributions to~\cite{Gre26,vD26} are taken from~\cite{Mur26} and that to~\cite{Kom26} from~\cite{Ban26}. The development for Theorem~\ref{thm:ff} includes the formalization of Stepanov's method from~\cite{Stacks}. All of this code is distributed under the Apache License 2.0, and each adapted file names its source.

The developments also share code with one another. Those for Theorems~\ref{thm:ff} and~\ref{thm:cubic} adapt code from~\cite{Repo1}, that for Theorem~\ref{thm:odd} from~\cite{Repo1,Repo3}, that for Theorem~\ref{thm:su3} from~\cite{Repo1,Repo3,Repo4}, and that for Theorem~\ref{thm:sl3h} from~\cite{Repo1,Repo3,Repo4,Repo5}. Each development contains its own copy of the shared code and proves every step it uses.

\section*{Statement on the use of AI}

This work was produced by AI agents in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. All agents ran on Grok. Dates and times below are in US Eastern time.

\emph{Discovery and proof.} A team of agents began work on the open cases of Serre's conjecture at about 3:25 a.m.\ on 30 December 2026. Its initial brief mentioned Calegari's blog posts of 23 and 25 December~\cite{Cal26b} only for their results on lattices of real rank one. By 4:40 a.m.\ an agent had written, and a reviewer had checked, a criterion for centrality of the congruence kernel that uses commutators with a fixed noncentral element. The full text of Calegari's manuscript~\cite{Cal26}, which contains his announcement, was made available to the team at 4:50 a.m. Between 4:56 and 5:00 a.m.\ agents were asked to adapt its restriction step to other families, and at 5:10 a.m.\ they were told of the announcement. A draft written by 5:21 a.m.\ adapted~\cite[Section~4.1]{Cal26} and applied it to ternary unitary groups. The half-turn and the plane through $e_0$ and $ge_0$ used in Section~\ref{sec:su3} come from that draft. At 6:37 a.m.\ one agent was assigned Ihara's case, with a reference to the announcement.

The common scheme of Section~\ref{sec:method} arose in the evening of the same day, in the work of an agent assigned separately to the problem, who first excluded nonabelian layers for the Hamilton quaternions. Its first draft cited Calegari's announcement. The scheme was then extended, partly by other agents, to the six cases treated here. The informal proofs of all six theorems were written by four agents on 30 December 2026. They build on earlier drafts produced in the same search, some of which assumed published or preprinted theorems and some of which needed corrections after review. The records of the search show when the manuscript~\cite{Cal26} was available and do not show how far the announcement influenced the choice of problems.

\emph{Formalization.} Teams of agents wrote the six Lean proofs, which were completed on 1 January 2027. The developments share code with one another and with earlier formalizations from the same search. In several places they replace theorems cited in the informal proofs by direct arguments. On the same day further agents packaged each development as a standalone repository: they arranged the code in modules, renamed namespaces, removed some unused code, assembled checks on the definitions and wrote the documentation.

\emph{Literature search.} AI agents searched the literature from 30 December 2026 to 1 January 2027. The search covered arXiv, zbMATH, Crossref, Semantic Scholar, OpenAlex, Zenodo, Hexagon, Diderot, other preprint servers, the Palomar registry, collections of open problems, MathOverflow, GitHub, more than 200 public repositories of proofs, and homepages and blogs of authors working on the subject. The last checks, on the afternoon of 1 January 2027, found no new claim and no publication of Calegari's announced proof. Some older works are cited through later accounts, as indicated in the text. The search cannot exclude unpublished work.

\emph{Review.} Separate agents checked fidelity to the sources and novelty. For each development five further agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 1 January 2027 in its form before packaging. For each repository two further agents then checked citations, provenance and metadata against the sources. No human expert has reviewed this work.

\emph{Writing.} An agent wrote this paper from the Lean proofs and the earlier informal accounts, and checked its statements against the formalizations.

\end{document}